\documentclass[orivec,envcountsame,envcountsect]{llncs}
\usepackage[b5paper,textwidth=13.5cm,textheight=20.7cm,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{lmodern,microtype,booktabs,enumitem}
\usepackage[nosort]{cite}
\usepackage[colorlinks,allcolors=black,citecolor=blue,urlcolor=blue,pdfusetitle]{hyperref}
\newcommand{\secref}[1]{{\hypersetup{linkcolor=blue}\ref{#1}}}
\usepackage{bookmark}
\AddToHook{env/proof/end}{\unskip\nobreak\hfill\quad\(\square\)}
\AddToHook{cmd/appendix/after}{}
\newcommand{\F}{\mathbb F_2}
\newcommand{\shP}{\#\mathrm{P}}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\im}{im}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\mean}[1]{\langle #1\rangle}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\title{Computational Complexity and Cohomological Detectability of QAOA on Cell Complexes}
\author{Quinn Oakley, Andrew Todd}
\institute{Department of Computer Science, University of California, Davis}
\begin{document}
\maketitle
\pagestyle{myheadings}
\begin{abstract}
We study the quantum approximate optimization algorithm (QAOA) for a generalization of MaxCut to cell complexes. At depth one, every fixed-order cost moment is polynomial-time computable on graphs and simplicial complexes of fixed dimension. On square complexes, however, exact evaluation becomes $\shP$-hard at the third moment for generic fixed angles. We also characterize which cohomology classes the moments distinguish from the trivial class at some common angles. On graphs, moments through order $k$ at depth $p$ detect precisely the classes pairing nontrivially with a cycle of length at most $(2p+1)k$. On square complexes, the second moment at depth one can detect a class whose shortest such cycle has arbitrarily large support. Yet the gap between the normalized second moments for this class and the trivial class can remain exponentially small even after maximization over all common QAOA angles.
\end{abstract}

\section*{Contents}
\begingroup
\hypersetup{linkcolor=blue}
\makeatletter
\let\authcount\@gobble
\let\l@title\@gobbletwo
\let\l@author\@gobbletwo
\setlength{\parskip}{3pt}
\@starttoc{toc}
\makeatother
\endgroup

\newpage
\section{Introduction}

The quantum approximate optimization algorithm (QAOA) was introduced for combinatorial optimization~\cite{Farhi2014a}. Its original analysis of MaxCut exploited the fact that after $p$ layers the probability of cutting an edge depends only on its radius-$p$ neighborhood. This observation led to approximation guarantees on cubic graphs at depths one, two and three~\cite{Farhi2014a,Wurtz2021a,Song2026}. On regular graphs of girth greater than $2p+1$, every edge contribution can be computed on a tree~\cite{Marwaha2021,Basso2022a}. The conjecture that angles optimized on this tree guarantee its cut fraction as an approximation ratio on every regular graph of the same degree~\cite{Wurtz2021b} fails at depth two~\cite{Binkowski2026}. Locality also allows direct comparisons with classical algorithms~\cite{Farhi2020,Barak2022,Farhi2025,Morone2026}. On cycles of length at least $2p+2$, a classical radius-$p$ rule can exceed the optimal QAOA cut fraction $(2p+1)/(2p+2)$ for every $p\ge1$~\cite{Marwaha2026,Kol2026,Vijendran2026}.

The analysis of local algorithms extends to more general parity objectives~\cite{Farhi2014b,Marwaha2022}. On sparse random Max-$q$-XOR with even $q\ge4$ and sufficiently large fixed average degree, a coupled overlap gap property limits performance at sublogarithmic depth~\cite{Chou2022}. For certain oracle objectives QAOA has a provable query advantage~\cite{Montanaro2024,Herman2026}. The complexity of sampling the circuit output can differ sharply from that of optimization. The postselection argument for commuting circuits~\cite{Bremner2011} extends to one-layer QAOA~\cite{Farhi2016}. For some two-local costs with an obvious optimum, efficient classical sampling with constant multiplicative error would collapse the polynomial hierarchy~\cite{Abolins2026}. Exponential lower bounds for small additive sampling error rely on an average-case hardness conjecture~\cite{Dalzell2020}. Estimating individual probabilities to exponential precision can itself be hard on average~\cite{Krovi2022}.

Computing the expected cost can be much easier than sampling the output. Closed formulas give the one-layer mean for MaxCut on arbitrary graphs~\cite{Wang2018} and for general Ising costs~\cite{Ozaeta2022}. With angles supplied as input, exact evaluation of the MaxCut mean at any fixed depth $p\ge2$ was first shown to be NP-hard~\cite{Wang2025} and then $\shP$-hard~\cite{Hadfield2026}. The latter result holds even for a single two-qubit correlator. Small neighborhoods permit exact local simulation~\cite{Zhuang2021,Wang2025}, and randomized additive estimates are available at depth two on planar and bipartite graphs~\cite{Bravyi2021b}. Low moments have also been used to study fluctuations in random spin models~\cite{Farhi2022,Claes2021,Basso2022b}. We ask whether increasing the moment order alone can make exact evaluation hard at depth one.

In MaxCut the cut edges form the support of the coboundary of a vertex assignment. We extend this description to finite simplicial and cubical $d$-complexes in which two closed cells are disjoint or meet in a common face. Examples include triangulations and cubulations of manifolds~\cite{Pachner1991,Adiprasito2020}, finite $\mathrm{CAT}(0)$ cube complexes~\cite{Caprace2011}, random simplicial complexes~\cite{Meshulam2009} and high-dimensional expanders~\cite{Kaufman2016,Evra2024,Lubotzky2019a,Lubotzky2019b}. Chain complexes and simplicial models also have many applications in quantum information~\cite{Lloyd2016,Matsue2016,Okay2017,Hayakawa2022,Panteleev2022,Okay2023,Hayakawa2026,Banka2026,Sun2026,Leditto2026a,Kharoof2026,Rey2026,Leditto2026b,Li2026}. In our model each $(d-1)$-cell carries a bit, and each $d$-cell specifies a target parity for its boundary bits. With $m$ parity constraints, the number satisfied takes values in $\{0,\ldots,m\}$, so its first $m$ moments determine its distribution. Our second question is which changes in the target parities the first few moments can detect.

Since a bit can occur in arbitrarily many constraints, a single QAOA layer can have unbounded two-qubit gate depth~\cite{Bravyi2021a}. With the transverse-field mixer, the Pauli expansion~\cite{Matsumine2019,Hadfield2023,Brady2026,Braydwood2026} expresses the one-layer $k$-th moment as a weighted sum over sets $F$ of at most $k$ top cells and cost-layer selections $A$ satisfying $\partial A=\partial F$ modulo two. Every cell eligible for $A$ contains a facet in $\partial F$. An eligible simplex therefore has at most one vertex outside $\partial F$. Grouping simplices by that vertex leaves only a bounded number of parities to combine, giving polynomial-time evaluation on graphs and simplicial complexes for fixed dimension and order.

On square complexes the first two moments remain tractable. At order three, equations on opposite edges can encode a weighted count of even subgraphs. We isolate the count by ensuring that exactly one triple of squares has all nine required edges in its boundary. For every fixed angle pair satisfying Eq.~\eqref{eq:generic}, exact evaluation is $\shP$-hard at each fixed order $k\ge3$, even with all targets odd and all but nine edges of degree at most three. With at most eight edges of unbounded degree, every fixed order is tractable. For a specified Pauli $Z$ correlator the threshold is ten edges. In cubical dimension three we prove tractability through order six and hardness from order eight, leaving order seven open. The reduction extends to all higher fixed dimensions. All fixed orders are tractable at exceptional angles. At any fixed angles, deterministic polynomial time suffices for inverse-polynomial additive accuracy in our arithmetic model.

The same boundary equation governs sensitivity to the target cochain $b$. Adding a coboundary generalizes switching on signed graphs~\cite{Zaslavsky2012} and preserves the cost distribution by bit-flip symmetry~\cite{Maciejewski2025}. At one layer $F+A$ is a cycle, and $b$ enters only through $(-1)^{b\cdot(F+A)}$. At depth $p$ we obtain a cycle by adding all cost-layer selections to $F$. We prove that moments through order $k$ distinguish the class of $b$ from zero at some common angles exactly when a resulting cycle pairs oddly with $b$. Along a suitable line in angle space the leading contributions have the same phase, ruling out cancellation. At one layer, testing for an odd pairing requires just one more linear equation, $b\cdot(F+A)=1$. For fixed dimension and order, detection thus takes polynomial time even when exact evaluation is $\shP$-hard.

On regular $q$-uniform hypergraphs of Berge girth greater than $2p+1$, the Max-$q$-XOR mean is independent of all clause signs~\cite{Basso2022a}. On arbitrary simple graphs we prove that moments through order $k$ detect the class of $b$ precisely when a cycle of length at most $(2p+1)k$ pairs oddly with $b$. For MaxCut this is an odd cycle. On a closed connected surface the first detecting order for the nonzero class equals the minimum number of radius-$p$ balls covering the dual graph. On square complexes the one-layer mean is independent of the target, yet the second moment can detect a class whose shortest oddly paired cycle has arbitrarily large support.

A detectable difference can nevertheless be small. Numerical studies of graph distinguishability considered angle-averaged energy gaps and output Hamming weights~\cite{Szegedy2019,Beasley2026}. We fix the complex and maximize the absolute difference between moments of the satisfied fraction over common angles. On graphs at fixed depth and order, every positive gap from the trivial class is at least inverse polynomial in the number of edges. In our square complexes, adding squares outside all top cycles preserves the witnessing cycle and detecting order but reduces the second-moment gap from inverse polynomial to exponentially small. At each fixed depth we also construct targets with disjoint cost distributions at all angles and exponentially close normalized moments at every order. If two targets give identical cost distributions under uniform random assignments, the Grover mixer preserves this equality at every depth~\cite{Headley2023,Bridi2024}. The transverse-field mixer can distinguish such targets on a connected square complex.

Section~\secref{sec:expansion} derives the moment expansion, and Section~\secref{sec:complexity} treats exact and approximate evaluation. Sections~\secref{sec:detection} and~\secref{sec:signals} characterize detection and bound the gaps. Section~\secref{sec:mixers} compares mixers, and Section~\secref{sec:discussion} discusses open problems. The appendices give the higher-dimensional reduction and the analysis of six measured cubes.

\section{Cellular parity constraints and QAOA}\label{sec:expansion}

Let $X$ be a finite simplicial or cubical $d$-complex, $d\ge1$, with $m>0$ top cells and $n$ cells of dimension $d-1$, called facets. Each closed cell is a combinatorial simplex or cube with all its faces present. Two closed cells are disjoint or meet in a common face. In particular, graphs are simple. A facet's degree counts incident top cells. Each top cell has $r=d+1$ facets in the simplicial case and $r=2d$ in the cubical case.

We use cellular chains and cochains with coefficients in $\F$~\cite{Hatcher2002}. In the cellular bases the top boundary and coboundary maps are
\begin{equation}\label{eq:boundary}
 \partial\colon C_d(X;\F)\longrightarrow C_{d-1}(X;\F),
 \qquad
 \delta=\partial^{\mathsf T}\colon C^{d-1}(X;\F)\longrightarrow C^d(X;\F).
\end{equation}
The column $\partial\sigma$ indicates the facets of $\sigma$. Identify cell sets with their binary indicators, as chains under $\partial$ and cochains under $\delta$. Thus $+$ denotes symmetric difference and $|\cdot|$ Hamming weight. For $b\in C^d(X;\F)$ and $x\in C^{d-1}(X;\F)$, the number of satisfied equations $(\delta x)_\sigma=b_\sigma$ and its optimum are
\begin{equation}\label{eq:classical}
 C_b(x)=m-|\delta x+b|,\qquad
 \max_x C_b(x)=m-\operatorname{dist}(b,\im\delta).
\end{equation}
For $b=\mathbf1$ this gives MaxCut on graphs. On triangular complexes $x=\mathbf1$ satisfies every such equation. Even in this case we can ask how the QAOA cost is distributed.

Put one qubit on each facet. Write $X_T$ and $Z_S$ for products of Pauli matrices on facet sets $T$ and $S$, and $\chi_b(L)=(-1)^{b\cdot L}$ for a $d$-chain $L$. The diagonal cost operator, defined by $C_b\ket{x}=C_b(x)\ket{x}$, and the mixer are
\begin{equation}\label{eq:hamiltonians}
 C_b=\frac12\left(mI+\sum_{\sigma\in X(d)}\chi_b(\sigma)Z_{\partial\sigma}\right),
 \qquad B=\sum_{e\in X(d-1)}X_e,
\end{equation}
where $X(j)$ denotes the set of $j$-cells. For depth $p\ge0$, moment order $k\ge1$ and angles $\theta=(\boldsymbol\beta,\boldsymbol\gamma)\in\mathbb R^{2p}$, let
\begin{equation}\label{eq:state}
 \begin{aligned}
 \ket{\psi_p(b;\theta)}
 &=e^{-\mathrm{i}\beta_p B}e^{-\mathrm{i}\gamma_p C_b}\cdots
   e^{-\mathrm{i}\beta_1 B}e^{-\mathrm{i}\gamma_1 C_b}\ket{+}^{\otimes n},\\
 M_{p,k}(b;\theta)&=\mean{C_b^k}_{\psi_p(b;\theta)}.
 \end{aligned}
\end{equation}
The product is empty at $p=0$. We also study correlators $\mean{Z_S}_{\psi_p(b;\theta)}$ for specified $S$, suppressing angles and states when clear.

\subsection{Propagation of chains}

In the Pauli expansion~\cite{Wang2018,Matsumine2019,Hadfield2023} of $2^k C_b^k$, let $a_{k,F}$ count ordered words whose cells of odd multiplicity form $F$, treating $mI$ as $m$ constant choices. Then $a_{k,F}>0$ exactly for $|F|\le k$, with $a_{k,F}=k!$ for $|F|=k$. To propagate $\chi_b(F)Z_{\partial F}$ backwards, write the Pauli part as $X_T Z_{\partial L}$. Start at $(T,L)=(\varnothing,F)$. For $j=p,\ldots,1$ proceed as follows.
\begin{enumerate}[leftmargin=*]
\item Set $S=\partial L$. Toggle $U_j\subseteq S$ by replacing $T$ with $T+U_j$, and multiply by
\begin{equation}\label{eq:mixerfactor}
 (\mathrm{i}\sin 2\beta_j)^{|U_j|}(\cos 2\beta_j)^{|S|-|U_j|}.
\end{equation}
\item For the active set $E_j=\supp(\delta T)$, choose $A_j\subseteq E_j$, add $A_j$ to $L$, and multiply by
\begin{equation}\label{eq:costfactor}
 \chi_b(A_j)(-\mathrm{i}\sin\gamma_j)^{|A_j|}(\cos\gamma_j)^{|E_j|-|A_j|}.
\end{equation}
\end{enumerate}
Indeed, for a Pauli involution $P$ anticommuting with $Q$, conjugation by $e^{\mathrm{i}tP}$ gives $Q\cos(2t)+\mathrm{i}PQ\sin(2t)$. A selected cost Pauli crosses $X_T$ once with a minus sign. Since $\bra{+}^{\otimes n}X_T Z_{\partial L}\ket{+}^{\otimes n}=\mathbf1_{\{\partial L=0\}}$, only terms with zero boundary survive. Thus each surviving sequence of choices ends at a cycle
\begin{equation}\label{eq:terminal}
 L=F+A_p+\cdots+A_1\in\ker\partial,
 \qquad\text{with total target sign }\chi_b(L).
\end{equation}
We call $F$ the seed, its elements the measured cells, and such a sequence a history. Reachability refers to the allowed choices, independently of any special angles at which a coefficient vanishes.

At one layer we drop the layer indices and put $E=\supp(\delta U)$. We obtain
\begin{align}
 \mean{Z_S}
 &=\sum_{U\subseteq S}(\mathrm{i}\sin2\beta)^{|U|}(\cos2\beta)^{|S|-|U|}
       \sum_{\substack{A\subseteq E\\ \partial A=S}}
       \chi_b(A)(-\mathrm{i}\sin\gamma)^{|A|}(\cos\gamma)^{|E|-|A|}.
 \label{eq:affine}\\
 M_{1,k}(b;\theta)
 &=2^{-k}\sum_{|F|\le k} a_{k,F}\chi_b(F)\mean{Z_{\partial F}} .
 \label{eq:moment}
\end{align}
For $S=\partial F$, the inner sum in Eq.~\eqref{eq:affine} weights solutions of a binary linear system. Detection needs only a feasibility test with one extra parity equation.
\section{Classical complexity at one layer}\label{sec:complexity}

The input lists the cells and their incidences. We fix the dimension, moment order and support bound for correlators. For exact evaluation we represent the sines and cosines of $2\beta$ and $\gamma$ by rational coordinates in a fixed real algebraic number field and adjoin $\mathrm{i}$ for arithmetic. Tractability means deterministic polynomial time for every target and all such angles unless stated otherwise. Hardness is under polynomial-time Turing reductions. The algorithms and reductions are unconditional. Separating the tractable and $\shP$-hard cases assumes $\mathrm{FP}\ne\shP$.

\begin{theorem}\label{thm:complexity}
At depth one, exact evaluation of $M_{1,k}(b;\theta)$ is tractable for every fixed $k$ on graphs and simplicial complexes. On square complexes it is tractable for $k\le2$ and $\shP$-hard for every fixed $k\ge3$. On cubical complexes of any fixed dimension $d\ge3$, it is $\shP$-hard for every fixed $k\ge8$. The first three moments are tractable in all these dimensions and the first six in dimension three. Both hardness results hold even for $b=\mathbf1$ at any fixed angle pair satisfying
\begin{equation}\label{eq:generic}
 \sin 2\beta\ne0,\qquad \sin\gamma\cos\gamma\ne0,\qquad |\tan\gamma|\ne1.
\end{equation}
\end{theorem}

On square complexes, if at most eight edges exceed a fixed degree bound, every fixed-order moment is tractable. The third moment is already $\shP$-hard when all but nine edges have degree at most three. For a specified correlator $\mean{Z_S}$, evaluation is tractable whenever $|S|\le9$. At $|S|=10$ the construction for the third moment gives $\shP$-hardness with the same degree bound. Both reductions use $b=\mathbf1$ and work at every fixed angle pair satisfying Eq.~\eqref{eq:generic}.

The algorithms evaluate all bounded-support correlators on graphs and simplicial complexes and all correlators on at most $27$ squares in cubical dimension three. For larger supports arising from at most six measured cubes, we use the structure of $\partial F$. If Eq.~\eqref{eq:generic} fails, every fixed-order moment and bounded-support correlator is tractable on all these complexes.

\subsection{Algorithms from the incidence matrix}\label{sec:algorithms}

For fixed $k$, Eq.~\eqref{eq:moment} has only polynomially many seeds $F$. Each gives a correlator with $S=\partial F$ and at most $2^{rk}$ choices of $U\subseteq S$ in Eq.~\eqref{eq:affine}. Write $\partial_E$ for the restriction of $\partial$ to the active columns $E$. Gaussian elimination either detects infeasibility or gives the affine space $A_0+\ker\partial_E$. The weight factors over columns. Suppose we can partition them into blocks sharing only a bounded set of rows. Enforce each block's private rows and tabulate its weights by the parities on the shared rows. Combine the tables $f,g$ by binary convolution
\begin{equation}\label{eq:convolution}
 (f*g)(y)=\sum_z f(z)\,g(y+z),
\end{equation}
where $y,z$ are parity vectors. After combining all blocks, read the entry at the required parity. With no shared rows the convolution reduces to multiplication. The bit complexity is polynomial since a common denominator raised to $O(n+m)$ clears all products, and summing exponentially many terms adds only polynomially many bits.

On graphs and simplicial complexes, the geometry gives such a decomposition directly. Let $V$ be the vertices of $S$. Each active simplex has a facet in $U$, hence at most one vertex outside $V$. Group the simplices by that vertex, placing those contained in $V$ in one further group. Each group has bounded size, and every row involving an exterior vertex is private to one group. We can therefore enumerate each group separately and combine the tables on the bounded set of rows in $V$.

When Eq.~\eqref{eq:generic} fails we can evaluate the sum on any complex. If $\sin2\beta=0$ or $\sin\gamma=0$, a nonzero term requires $S=\varnothing$. If $\cos\gamma=0$, only $A=E$ needs testing. Finally, if $|\tan\gamma|=1$, factor out $(\cos\gamma)^{|E|}$ and parameterize $A$ by free bits. Each selected column contributes $\pm\mathrm{i}$, so the exponent of $\mathrm{i}$ is a signed sum of affine parities. Modulo four each parity equals the square of its integer affine lift. With the square terms left intact, this quadratic has even linear and mixed coefficients, so the polynomial-time algorithm for periodic quadratic half Gauss sums applies~\cite{Bu2022}.

For general angles, the cost of enumeration depends on how the kernel splits. Choose a column basis of $\partial_E$ and join each nonbasis column to the basis columns in its expansion. The resulting dependencies form a kernel basis, so the kernel splits over the connected components. If $a$ is the largest component nullity over feasible $F,U$, enumeration takes $2^a\,\mathrm{poly}(N)$ time for input length $N$. Section~\secref{sec:detection} relates this bound to cohomology.

\subsection{Cubical incidence constraints}

For $d\ge2$, the vertices of a $d$-cube outside one facet form an entire opposite facet. Grouping by a single exterior vertex therefore no longer separates the equations. To isolate the facets of high degree in $U$, fix a bound $D$ and enumerate the bits on the at most $D|U|$ active columns containing a facet of $U$ of degree at most $D$. The remaining facets of $U$ index the base rows $H$. Without a degree bound take $H=U$. Every remaining column meets $H$.

\begin{lemma}\label{lem:pages}
Let $V$ contain the vertices of $S$ and, for a moment term, of all measured cells in $F$, with $|V|$ bounded. After enumerating a bounded number of further columns, each remaining cube is a prism over a unique base facet in $H$, with its opposite facet entirely outside $V$. We call such a prism a page. Impose the rows outside $H$ and discard coordinates constant on the resulting affine space. At an exterior vertex $x$, group the remaining pages by the endpoint $a\in V$ of their radial edge $xa$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The base facets of different groups at $x$ have disjoint vertex sets.
\item In a group, the sets of $d-1$ edge directions at $a$ of the base facets correspond bijectively, direction by direction, to those of the opposite facets at $x$. Every subset obtained by deleting one direction occurs in at least two members of the group. Each group has at least $d$ pages, and every opposite facet has a partner from another group.
\item If the remaining equations outside $H$ split into blocks of bounded nullity, the weighted sum is polynomial-time computable. In particular, this holds when all these rows contain at most two remaining columns.
\end{enumerate}
\end{lemma}
\begin{proof}
A facet and a vertex outside it determine at most one cube, since no proper face contains both. Enumerate the columns with such an extra vertex in $V$. Each remaining prism has a base row, an opposite row and side rows over the base ridges. Fix a solution of the rows outside $H$. Each remaining coordinate restricts to a linear form on the homogeneous kernel. Discard the fixed coordinates and call each remaining form its page's \emph{label}. Its value on a kernel vector is the corresponding bit. The labels in each row outside $H$ sum to zero, so each page has a partner in every such row containing it.

If two pages through $x$ share a base vertex, their common face contains the radial edge, the unique edge of either page from $x$ to $V$. This proves (a). For (b), the radial edge and one further direction determine the intervening square, so transport across it is bijective. The side rows give the deletion condition. The $d-1$ deletions of a given member require distinct partners, giving at least $d$ pages in the group. A partner on the opposite row must lie in another group because the opposite facet and radial edge determine at most one page.

For (c), enumerate each block with its affine offsets and combine by Eq.~\eqref{eq:convolution}. Binary rows identify homogeneous coordinates. More generally, we may replace homogeneous rows by relations valid on their kernel that imply the original rows. Elimination tests both implications, and the particular solution supplies the offsets.
\end{proof}

On square complexes, a row outside $H$ with three or more remaining pages requires $|H|\ge9$. The groups at $x$ are disjoint stars. By the side equations the graph of remaining base edges has minimum degree two. Three pages on an opposite row require three stars with at least two leaves each, hence at least nine vertices and nine edges. On a side row, three pages lie in one star and need three distinct opposite partners. These six pages in at least two stars require at least eight vertices, one of degree at least three. Thus $2|H|\ge3+7\cdot2=17$ in this case as well.

For $|H|\le8$ every row outside $H$ therefore has at most two remaining columns. Lemma~\ref{lem:pages}(c) gives tractability at every fixed order if all but eight edges have bounded degree. Even with unbounded degrees this covers all correlators with $|S|\le8$, hence the first two moments. For $|S|=9$ the correlator vanishes, since a sum of square boundaries has even size.

In dimensions $d\ge3$, three measured cubes can give rows of size three, but the geometry forces these rows to occur together. At a given $x$ a measured cube supplies at most $d$ base facets. Within one group they all contain its center, and facets of that cube in different groups must be opposite. Thus at most $3d$ pages pass through $x$ when $|F|\le3$.

Suppose a side row contains at least three pages. In one group there are then three direction sets $R\cup\{t_i\}$, $1\le i\le3$, with $|R|=d-2$. For each $u\in R$, the three deletions of $u$ require at least two further members, since a new member missing $u$ can contain at most two of the $t_i$ along with $R\setminus\{u\}$. Different $u$ require different new members. Each page in this group needs a distinct opposite partner outside it. Counting the pages through $x$ gives the contradiction
\begin{equation}\label{eq:sidecount}
 3d\ \ge\ 2\bigl(3+2(d-2)\bigr)=4d-2>3d.
\end{equation}

An opposite row of size at least three requires exactly three groups of size $d$. Each group consists of all $(d-1)$-subsets of a set of $d$ directions. Indeed, starting from one member, we need one neighbor for each deletion. The neighbors must also be pairwise adjacent by the same count, so they all add the same direction. Two different such families in the exterior link share at most one member. Since every opposite facet needs a partner and $d>2$, the three families coincide.

Every opposite row at $x$ is therefore a triple. Along each common ridge the binary side rows match the pages of one triple bijectively to those of the next. The same argument applies at every corner of each opposite facet, so three initial bits determine the entire component. All other components have only binary rows. Lemma~\ref{lem:pages}(c) now gives tractability through order three for every fixed $d\ge3$.

\subsection{Evaluation through the sixth moment in dimension three}\label{sec:six}

With up to six measured cubes the $3d$ bound no longer applies. We track which pages carry the same label and which opposite squares they meet. At an exterior vertex $x$, the base squares of a group give a simple link graph of minimum degree two at their center. Its edges correspond to opposite squares, hence to edges in the link at $x$. Binary side rows identify labels along paths through degree-two directions. Within a group we call each class of pages connected by these identifications and the chosen pairings in other side rows a \emph{visit}. Visits in one group use disjoint link edges even when their labels agree.

\begin{lemma}\label{lem:visits}
Suppose the side equations reduce to identifications, with at most four visits per exterior vertex. After pairwise cancellation of equal labels in an opposite row, a relation on three or four distinct labels propagates unchanged through the incident visits unless at some vertex four visits have labels $a,b,c,c$ with $a+b+c=0$. In this case, called a \emph{switch}, the indicators $M_a,M_b,M_c,M'_c$ of the four sets of link edges satisfy $M_a=M_b=M_c+M'_c$. Without switches the sum is polynomial-time computable.
\end{lemma}
\begin{proof}
A row on four distinct nonzero forms summing to zero has no proper nonempty dependence. Thus every occupied link edge uses all four visits. The same holds for a triple with just three visits. Any fourth label occurs in a row with a subset of the triple, so it repeats one of its labels, say $c$. Substituting $c=a+b$ in the row for a link edge $e$ gives
\begin{equation}\label{eq:mask}
 0=M_a(e)a+M_b(e)b+\bigl(M_c(e)+M'_c(e)\bigr)(a+b).
\end{equation}
Comparing coefficients of $a,b$ gives the stated identity. If the four edge sets form simple cycles, they share edges pairwise, since edge-disjoint cycles cannot sum to a simple cycle and one cycle cannot properly contain another. The visits thus belong to distinct groups. Four triangles are impossible because the symmetric difference of two triangles has even size. With one or two quadrangles and the rest triangles, the common cycle of $a,b$ is respectively a triangle or a quadrangle. In either case two triangles split a quadrangle along a diagonal.

Form blocks using the side identifications and original opposite rows before merging globally equal forms. Without switches, every occupied edge at a vertex of a surviving relation carries the same labels. Continuing across opposite squares and side identifications therefore closes a block determined by at most four bits. Elsewhere equalities alone imply the opposite rows. Lemma~\ref{lem:pages}(c) applies.
\end{proof}

To apply this criterion to moment terms we may assume that $|F|=6$. For $|F|<6$, add $6-|F|$ disjoint cubes to $F$ and toggle one square on each. The new rows force the added bits to one, so assigning them unit weights preserves the sum without division by a trigonometric factor. Let $r_f$ count the measured cubes containing a square $f$. Only odd multiplicities contribute to the boundary, so
\begin{equation}\label{eq:seedboundary}
 |S|=\sum_f\bigl(r_f-2\lfloor r_f/2\rfloor\bigr)=36-2t,
 \qquad t=\sum_f\lfloor r_f/2\rfloor .
\end{equation}
Proposition~\ref{prop:small} in Appendix~\secref{app:small} handles arbitrary supports of size at most $26$. A support of size $27$ gives zero by parity, since every cube has six facets. Thus only $|S|\ge28$, or equivalently $t\le4$, remains for the sixth moment.

The remaining cases depend on how the measured cubes share squares. Call each shared square a join. If every join has multiplicity two, $t$ counts the joins. After gluing the cubes only along joins, the side equations may hold separately at each copy of an edge or couple different copies. Appendices~\secref{app:chains} and~\secref{app:separate} treat the first case and Appendix~\secref{app:contacts} the second. For higher multiplicities, Appendices~\secref{app:stars} and~\secref{app:cyclic} treat forests and cycles in the cube--square incidence graph. Together these cases prove tractability through order six.
\subsection{Counting even subgraphs}

The hardness reductions use the boundary equations to impose even degree at each vertex of a graph $G$. A solution then contributes a weight determined by the number of selected edges. We write $E_G(z)=\sum_J z^{|J|}$, where $J$ ranges over the edge sets of these even subgraphs.

\begin{lemma}\label{lem:even}
For each fixed positive real algebraic $z\ne1$, computing $E_G(z)$ is $\shP$-hard on odd uniform subdivisions of simple cubic bipartite graphs supplied with a proper three-edge-coloring.
\end{lemma}
\begin{proof}
Counting perfect matchings in bipartite graphs~\cite{Valiant1979} remains $\shP$-complete in the cubic case~\cite{Dagum1992,Cai2021}. To ensure simplicity even if parallel edges are allowed, replace each edge by a fresh copy of $K_{3,3}$ minus one edge, joining its two deficient vertices to the original endpoints across the bipartition. Both joining edges are used or neither is, leaving $2!=2$ or $3!-2!=4$ internal matchings, respectively. Each perfect matching of the original $v$-vertex graph uses $v/2$ edges and omits $v$, so it has exactly $2^{v/2}4^v$ lifts.

In a cubic graph on $v$ vertices, $[z^v]E_G$ counts spanning $2$-factors, hence perfect matchings by complementation. Subdivision into paths of odd length $\ell$ gives $E_G(z^\ell)$, since each path is taken in full or omitted. Interpolate at $|E(G)|+1$ distinct such points in polynomial bit complexity. Hall's theorem gives a three-edge-coloring by successive perfect matchings. Along each path alternate the original color with another, starting and ending with the original.
\end{proof}

\subsection{Hardness of the third moment on square complexes}\label{sec:squarehard}

To encode $E_G$ in a square complex, we use nine base edges and arrange that only one seed of size at most three covers all nine in its boundary. The base consists of three internally disjoint paths $P_i=u_0u_i v_i v_0$, $1\le i\le3$. In this reduction $H$ denotes their fixed union, independently of the mixer choice $U$. Take $G$ from Lemma~\ref{lem:even} and label its three edge colors by $(1,2),(2,3),(3,1)$. Replace each edge by a three-edge path with private interior vertices. Write one such path as $xyzx'$ from left to right. For color $(i,j)$ add strips of three squares along $P_i$ forward and $P_j$ backward, identifying radial edges with the same endpoints. For example, $xy$ gives $xyu_i u_0$ and $xyv_j v_0$ in cyclic order.

Over one exterior edge the two base edges are disjoint. At an endpoint the stars at $u_0,v_0$ have no repeated edge by proper coloring. At $y,z$ the respective centers are $u_i,v_j$ and $v_i,u_j$, with disjoint stars since $i\ne j$. Squares on adjacent steps thus meet at the shared vertex or along a radial edge. On disjoint steps they meet only in the base. To distinguish the possible boundaries in the base, we will also use a cap on $P_i+P_j$. Project this six-cycle onto a fresh three-cycle by identifying antipodal vertices in the projection, and insert one square per edge of the six-cycle. The same disjointness of antipodal stars verifies the intersections. All nonbase edges have degree at most three.

Take $b=\mathbf1$ and $U=H$. All strips are active. Factoring out the cosines in Eq.~\eqref{eq:affine} leaves weight $a=\mathrm{i}\tan\gamma$ per selected square. For support in the base, each exterior edge pairs the two squares on its step, the internal radial rows equate successive steps, and the endpoint rows impose even degree on $G$. Thus selecting an edge of $G$ contributes $a^6$ and boundary $P_i+P_j$. A cap is likewise selected in full or omitted.

Before adding caps, let $Y_\lambda$ be the sum of strip weights for even subgraphs with base boundary $\lambda\in\{0,P_1+P_2,P_2+P_3,P_3+P_1\}$. Every even subgraph of the bipartite graph $G$ has even size, so
\begin{equation}\label{eq:even}
 \sum_\lambda Y_\lambda=E_G(|\tan\gamma|^6).
\end{equation}

To recover Eq.~\eqref{eq:even} from the full third moment in Eq.~\eqref{eq:moment}, we first subtract all terms for which $U$ misses a base edge. In each such term at most eight edges of $U$ have degree above three. After we enumerate the columns incident to the other edges of $U$, the bound following Lemma~\ref{lem:pages} leaves only binary rows outside the base. We can therefore compute the subtracted terms in polynomial time, both for the moment and for any specified correlator of bounded support. It remains to isolate the contributions with $H\subseteq U\subseteq S$.

\paragraph{Isolation when $\cos2\beta\ne0$.}
Add the edge $u_0v_0$ and the three measured squares
\begin{equation}\label{eq:measuredsquares}
 u_0u_1v_1v_0,\qquad u_0u_2v_2u_3,\qquad v_0v_3u_3v_2.
\end{equation}
The last two squares share $v_2u_3$, so the three have total boundary $S=H\cup\{u_0v_0\}$. Each meets a strip or cap in at most one base edge or vertex. Only these three squares contain three edges of $H$, and none contains more. Thus $H\subseteq U\subseteq\partial F$ and $|F|\le3$ force this seed. Its coefficient in the third moment is $-3!/2^3$. For the correlator on $S$ there is no such factor.

Toggling $u_0v_0$ makes the first square inactive and its row unsatisfiable. Thus $U=H$, the first square is forced, and the two chord squares are selected together or neither. Put $\lambda=P_2+P_3$. Selecting a cap on $\lambda$ exchanges the two strip boundaries at weight $a^6$. Dividing out the mixer and cosine factors and the forced weight $a$ gives
\begin{equation}\label{eq:capmatrix}
 \begin{aligned}
 \text{without the cap}\quad &Y_\lambda+a^2Y_0,\\
 \text{with the cap}\quad &(Y_\lambda+a^2Y_0)+a^6(Y_0+a^2Y_\lambda).
 \end{aligned}
\end{equation}
Subtracting the first expression from the second and dividing by $a^6$ gives $Y_0+a^2Y_\lambda$. The resulting system has determinant $1-a^4=1-\tan^4\gamma\ne0$ by Eq.~\eqref{eq:generic}. Keeping the strips fixed, permute the path indices in the measured squares and the cap. This lets $\lambda$ range over the three nonzero boundaries and recovers all four sums in Eq.~\eqref{eq:even}.

\paragraph{Isolation when $\cos2\beta=0$.}
Now only $U=S$ can contribute. Since the first measured square is inactive, we need another square on $u_0v_0$. Keep the three measured squares and take three new vertices $x,y,z$ disjoint from all strips. Add the eight squares listed below in cyclic vertex order.
\[
\begin{array}{c@{\quad}llll@{\qquad}c@{\quad}llll}
 J_1&u_0&v_0&v_3&u_2 &J_5&u_0&u_1&x&z\\
 J_2&u_2&v_3&v_1&u_1 &J_6&x&v_2&v_0&z\\
 J_3&u_1&u_2&v_2&x &J_7&v_0&v_1&y&z\\
 J_4&v_1&v_3&u_3&y &J_8&y&u_3&u_0&z
\end{array}
\]
Among $J_1,\ldots,J_4$ only $J_2$ meets all three others along edges. The last four form a fan at $z$ attached along $u_1x,xv_2,v_1y,yu_3$. The lists show that common vertex pairs with an original square or base edge form common edges. Thus intersections are faces and new internal edges have degree two. The eight squares have total boundary $S$. The square $J_1$ has three edges in $S$ and each of the others has one, so they are all active. None contains three edges of $H$, so Eq.~\eqref{eq:measuredsquares} still gives the unique possible seed.

The $u_0v_0$ row now forces $J_1$, and the internal rows then force all eight squares. Put $\lambda=P_2+P_3$. Dividing out $a^8$ and the common factors gives $Y_0+a^2Y_\lambda$. Adding the cap on $\lambda$, subtracting the uncapped expression and dividing by $a^6$ gives $Y_\lambda+a^2Y_0$. As in the first case, the determinant is $1-a^4\ne0$ up to sign. The same permutations, now applied also to $J_1,\ldots,J_8$, again recover all four sums. This proves hardness for the third moment and the ten-edge correlator under the stated degree restriction.

\paragraph{Higher orders.}
A single interpolation argument extends hardness from the third moment on squares and the eighth moment in higher dimensions (Theorem~\ref{thm:eight} in Appendix~\secref{app:higher}) to every higher fixed order. To recover lower moments from order $K$, adjoin $j$ disjoint single cells of total measured cost $D_j$. By Eqs.~\eqref{eq:affine} and~\eqref{eq:generic} their costs are independent Bernoulli variables of mean $\mu=(1+\sin(2r\beta)\sin\gamma)/2>0$. With $M_{1,0}(b)=1$, independence gives
\begin{equation}\label{eq:momentpadding}
 \mathbb E(C_b+D_j)^K
 =\sum_{h=0}^K\binom Kh M_{1,h}(b)\,\mathbb E D_j^{K-h}.
\end{equation}
In $\mathbb E D_j^{K-h}$, terms with distinct indices contribute $\mu^{K-h}\prod_{i=0}^{K-h-1}(j-i)$, while repetitions give lower powers of $j$. Thus the coefficients of $M_{1,h}(b)$ have distinct degrees $K-h$. Interpolating at $j=0,\ldots,K$ and solving in descending degree recovers every lower moment.

\subsection{Additive precision at fixed angles}\label{sec:precision}

\begin{proposition}\label{prop:precision}
For any fixed one-layer angles in the arithmetic model above, a deterministic algorithm approximates each fixed-order moment and each bounded-support correlator to additive error $2^{-s}$ in time $2^{O(s)}\,\mathrm{poly}(N)$, with constants depending on the angles, dimension and support or moment order. In particular inverse-polynomial additive accuracy is tractable without a degree bound.
\end{proposition}
\begin{proof}
The exact algorithms above leave only cubical complexes with $d\ge2$ and $\sin\gamma\cos\gamma\ne0$ to consider. For these complexes we show that the inner sum in Eq.~\eqref{eq:affine} decays exponentially in the number of active cells. Fix $U\subseteq S$ and assign independent uniform signs $\xi_e$ to the facets. The spin expansion~\cite{Brady2026,Braydwood2026} expresses the inner sum as
\begin{equation}\label{eq:spins}
 \mathbb E\left[\prod_{e\in S}\xi_e
 \prod_{\sigma\in E}
 \exp\left(-\mathrm{i}\gamma\,\chi_b(\sigma)\prod_{e\in\partial\sigma}\xi_e\right)\right].
\end{equation}
Indeed, after expanding the exponentials, averaging over the signs keeps precisely the monomials with even exponents. Condition on the signs in $S$. At most $\binom{|S|}{2}$ active cells meet $S$ in two or more facets, since two facets determine at most one cell. Each free sign occurs in at most $|S|$ factors by the same argument, pairing its facet with one in $U$.

To average over many signs independently, join two free signs whenever they occur in a common factor. This graph has maximum degree at most $(r-1)|S|$. Exclude isolated signs and those in the exceptional cells meeting $S$ more than once. Each other active cell has $r-1$ free signs, each sign occurs a bounded number of times, and every radius-two ball has bounded size. Greedily choosing signs at mutual distance at least three therefore gives at least $c|E|-C$ signs for constants $c,C>0$ depending only on $r,|S|$.

Averaging first over a chosen sign gives $\cos(\gamma H)$, where $H$ is the sum of the signed products on its incident cells with that sign removed. These products are independent uniform signs, since the cells share no other facet and each product has at least one free sign. For $j\ge1$ incident cells, independence gives $\mathbb E e^{2\mathrm{i}\gamma H}=(\cos 2\gamma)^j$. Hence
\begin{equation}\label{eq:spinbound}
 \mathbb E|\cos(\gamma H)|
 \le \sqrt{\mathbb E\cos^2(\gamma H)}
 =\sqrt{\frac{1+(\cos 2\gamma)^j}{2}}
 \le \sqrt{\frac{1+|\cos 2\gamma|}{2}}<1 .
\end{equation}
The chosen signs have disjoint neighborhoods, so the corresponding cosine factors depend on disjoint sets of free signs. Applying Eq.~\eqref{eq:spinbound} to each factor bounds the modulus of Eq.~\eqref{eq:spins} by $((1+|\cos 2\gamma|)/2)^{(c|E|-C)/2}$. We may therefore discard terms with $|E|$ above a sufficiently large constant times $s+\log(m+1)$. Their total error is at most $2^{-s-1}$ even over $(2m)^k2^{rk}$ choices for a moment or $2^{|S|}$ for a correlator. Enumerating the remaining sums in Eq.~\eqref{eq:affine} takes $2^{O(s)}\,\mathrm{poly}(N)$ time, and rounding the result within $2^{-s-1}$ gives the claimed accuracy.
\end{proof}

\section{Detection of cohomology classes by QAOA moments}\label{sec:detection}

For a facet cochain $y$, the bit flip $X_y$ conjugates $C_b$ to $C_{b+\delta y}$, commutes with $B$, and fixes the initial state. This bit-flip symmetry translates measured strings by $y$ and preserves the cost distribution~\cite{Maciejewski2025}. The cost distribution therefore depends on $b$ only through its cohomology class
\begin{equation}\label{eq:cohomology}
 [b]\in H^d(X;\F)=C^d(X;\F)/\im\delta .
\end{equation}
As $X$ has no cells above dimension $d$, this space pairs perfectly with the top cycles $\ker\partial$. We say that moments through order $k$ at depth $p$ detect $[b]$ if for some $1\le j\le k$ and some common angles $\theta$ one has $M_{p,j}(b;\theta)\ne M_{p,j}(0;\theta)$.

\subsection{An exact criterion}

Let $W_{p,k}\subseteq\ker\partial$ be the binary span of the terminal cycles in Eq.~\eqref{eq:terminal} from seeds of size at most $k$. A sum of reachable cycles need not be reachable. By linearity, a cochain vanishes on all reachable cycles exactly when it belongs to the annihilator $W_{p,k}^{\perp}\subseteq C^d(X;\F)$.

\begin{theorem}\label{thm:reach}
For all $p\ge0$ and $k\ge1$, the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The moments through order $k$ detect $[b]$.
\item For some $\theta$, $M_{p,k}(b;\theta)\ne M_{p,k}(0;\theta)$.
\item Some $L\in W_{p,k}$ has $b\cdot L=1$.
\end{enumerate}
Moreover, $W_{p,k}^{\perp}$ consists exactly of the shifts preserving the moments through order $k$ for every target and every choice of angles.
\end{theorem}
\begin{proof}
By Eq.~\eqref{eq:terminal}, shifts in $W_{p,k}^{\perp}$ preserve every term, proving (i)$\Rightarrow$(iii). Conversely, (iii) gives a reachable cycle pairing oddly with $b$. Set $2\beta_j=t$ and $\gamma_j=-t$ at every layer. In $M_{p,k}(0)-M_{p,k}(b)$, histories with $b\cdot L=0$ cancel and those with $b\cdot L=1$ contribute twice their weight at target zero. Both sine factors in Eqs.~\eqref{eq:mixerfactor} and~\eqref{eq:costfactor} give $\mathrm{i}\sin t$. Minimizing $\sum_j(|U_j|+|A_j|)$ over histories with $|F|\le k$ and $b\cdot L=1$ gives a lowest order $q$ with coefficient
\begin{equation}\label{eq:leading}
 [t^q]\bigl(M_{p,k}(0)-M_{p,k}(b)\bigr)
 =2^{1-k}\mathrm{i}^q\!
   \sum_{\substack{\text{minimizing histories}\\ b\cdot L=1}} a_{k,F}\ne0 .
\end{equation}
All multiplicities are positive, proving (iii)$\Rightarrow$(ii)$\Rightarrow$(i). Taking the initial target to be zero also proves necessity for shifts.
\end{proof}

For arbitrary targets $b,b'$, a moment difference requires some $L\in W_{p,k}$ with $(b+b')\cdot L=1$, but contributions can cancel. For example, take two disjoint triangles and interchange the trivial and nontrivial classes on them. The cost distribution is unchanged at every depth, although either triangle belongs to $W_{1,1}$ and pairs oddly with $b+b'$.

\begin{proposition}\label{prop:span}
At one layer and fixed $d,k$, a basis of $W_{1,k}$ is computable in polynomial time. If $\dim W_{1,k}=O(\log m)$, the same holds for every moment through order $k$ in the arithmetic model of Section~\secref{sec:complexity}, without a supplied basis.
\end{proposition}
\begin{proof}
For each feasible $F,U$ in Eqs.~\eqref{eq:affine} and~\eqref{eq:moment}, choose a solution $A_0\subseteq E$ and extend vectors on $E$ by zero outside $E$. The attainable cycles are precisely
\begin{equation}\label{eq:affinecycles}
 \{F+A:A\subseteq E,\ \partial A=\partial F\}
 =F+A_0+\ker\partial_E\ \subseteq W_{1,k}.
\end{equation}
Differences with $F+A_0$ give the entire kernel. Gaussian elimination on the translates and kernel bases for all feasible $F,U$ computes the span. To test detection, add $b\cdot A=1+b\cdot F$ to each system. This takes polynomial time even for the third moment on square complexes.

For evaluation, each feasible pair $F,U$ in Eq.~\eqref{eq:affinecycles} gives $2^{\dim\ker\partial_E}\le2^{\dim W_{1,k}}$ solutions, so direct enumeration suffices when $\dim W_{1,k}=O(\log m)$. On disjoint triangles $\dim W_{1,1}$ grows by one per triangle, yet enumeration remains efficient because each kernel component has bounded size.
\end{proof}

\subsection{Graphs and dual graphs}

Use the graph on top cells in which adjacency means sharing a facet, and write $B_p$ for the largest size of a radius-$p$ ball in this graph. Let $\mathcal Z_{\le s}$ be the span of top cycles of size at most $s$. Then
\begin{equation}\label{eq:balls}
 \mathcal Z_{\le k}\ \subseteq\ W_{p,k}\ \subseteq\ \mathcal Z_{\le kB_p}.
\end{equation}
A cycle of size at most $k$ can itself be the seed. Each toggled facet belongs to a previously visited cell, and each new cell contains a toggled facet. Thus the radius-$p$ balls about the seed cover the terminal cycle. For $[b]\ne0$ let $g_b$ be the least size of a cycle pairing oddly with $b$. The first detecting order lies between $\lceil g_b/B_p\rceil$ and $g_b$, within a constant factor at bounded arity, degree and depth.

\begin{proposition}\label{prop:cover}
Suppose each facet belongs to at most two top cells. In the dual graph, join cells across each degree-two facet and mark every cell incident to a degree-one facet. For a component $D$ let $\rho_p(D)$ be the minimum number of radius-$p$ balls covering it. Then $W_{p,k}$ has as a basis the unmarked components $D$ with $\rho_p(D)\le k$, viewed as top chains.
\end{proposition}
\begin{proof}
A cycle is constant on each component and zero on marked components. The covering argument gives necessity. For an unmarked component take a minimum covering set as the seed. In breadth-first order, toggle one parent facet for every cell of the next distance layer. Each such facet is in the current boundary and different children have different parent facets. Previously toggled facets are now internal. Thus every new cell sees exactly one toggle and all can be selected simultaneously. This builds the desired cycle.
\end{proof}

In particular, on a closed surface with connected dual graph $D$, the first detecting order of the unique nonzero top cohomology class is $\rho_p(D)$, regardless of orientability. Its mean first differs when $p$ reaches the graph radius. This covering construction also works inside any closed subcomplex with two incident top cells at each of its facets, by ignoring active cells outside the subcomplex.

\begin{theorem}\label{thm:graphs}
On a simple graph, $W_{p,k}$ is the span of the simple cycles of length at most $(2p+1)k$. In particular the first detecting order for a nonzero class is $\lceil g_b/(2p+1)\rceil$.
\end{theorem}
\begin{proof}
Let $L$ be a terminal cycle with seed $F$, where $|F|\le k$. Bisect each seed edge and root a shortest-path forest at the midpoints in the components meeting $F$. By the covering argument, one endpoint of each nonseed edge of $L$ is within $p-1/2$ of its nearest root and the other within $p+1/2$ of its nearest root. The walk through this edge between the two roots thus has length at most $(p-1/2)+1+(p+1/2)=2p+1$. The same bound holds for a seed half-edge.

Contracting the forest turns $L$ into an even multigraph on at most $k$ roots. Decompose it into simple cycles, allowing loops and parallel pairs. Lifting each cycle gives a closed walk of length at most $(2p+1)k$. Their binary sum is $L$ since the difference is a cycle in a forest. Decomposing the walks into simple cycles and suppressing the midpoints proves the required inclusion.

Conversely, a simple cycle of length $g$ is a closed subcomplex whose dual graph is a $g$-cycle. Partition it into $\lceil g/(2p+1)\rceil$ consecutive arcs of at most $2p+1$ cells each. A radius-$p$ ball about a middle cell covers each arc, so Proposition~\ref{prop:cover} realizes the cycle whenever $g\le(2p+1)k$. The formula follows from Theorem~\ref{thm:reach}, since a shortest oddly paired graph cycle can be taken simple.
\end{proof}

\subsection{Reachability at branching facets}

\begin{proposition}\label{prop:first}
For simplicial $d$-complexes, $W_{1,1}$ is spanned by the boundaries of $(d+1)$-simplices whose entire boundaries occur in $X$. For cubical $d$-complexes with $d\ge2$, $W_{1,1}=0$.
\end{proposition}
\begin{proof}
For a seed simplex $\sigma$, every other active simplex replaces one vertex $v$ of $\sigma$ by an exterior vertex $x$. For fixed $x$, the facet obtained by deleting $v,w$ from $\sigma$ and adding $x$ can occur only in the two replacements indexed by $v,w$. Its equation equates their bits, with missing replacements counted as zero. Each selected group therefore completes a simplex boundary with $\sigma$, whose own coefficient is determined by closure. Conversely, toggling all facets of $\sigma$ permits selecting any complete exterior group.

For a seed cube, each other active cube meets it in one facet. A nonempty selection requires at least two groups at an exterior vertex, each using at least $d$ base facets and sharing no base vertices by Lemma~\ref{lem:pages}. This is impossible for $d\ge2$, since a seed facet has only one disjoint facet.
\end{proof}

With more than two cells sharing a facet, a cycle covered by three radius-one balls need not be reachable from three measured cells. Place three squares in a row with boundary $v_0,\ldots,v_7$ in cyclic order. Take an exterior cycle $x_0,\ldots,x_{8\ell-1}$ for $\ell\ge3$, with indices modulo $8\ell$. Attach each $x_i x_{i+1}$ by two square pages to the boundary edges at positions $i$ and $i+4$ modulo eight, matching endpoints in that order. The stars at antipodal positions are disjoint, so intersections are faces. The radial and exterior equations force the pages to occur all together or not at all. Since each boundary edge occurs $2\ell$ times, the only nonzero top cycle is the set of all pages. The three original squares cover it at radius one.

For $|F|\le3$, every boundary edge must lie in a seed square. Otherwise each seed page covers at most one of the $2\ell$ pages over that edge, via a consecutive or antipodal edge. The original squares cover $3,2,3$ boundary edges and a page only one, forcing all three originals. Selecting all pages then requires toggling all eight boundary edges. The middle square sees two toggles, so it cannot be removed. A seed of four squares suffices. Take the end squares and one page over each boundary edge of the middle square. Toggle all eight boundary edges and select the remaining pages and both end squares. Thus the minimum covering number is three, but the first detecting order at depth one is four.
\section{The size of a detectable difference}\label{sec:signals}

Detection requires a nonzero difference at some common angles. To quantify it, we compare the moments of the satisfied fraction $C_b/m$ for two targets on the same complex. Define
\begin{equation}\label{eq:gap}
 \Delta_{p,k}(b,b')=\frac{1}{m^k}\max_{\theta}
       |M_{p,k}(b;\theta)-M_{p,k}(b';\theta)|.
\end{equation}
The maximum exists by continuity and periodicity.

\subsection{Short histories and the first differing moment}

\begin{proposition}\label{prop:short}
Fix $p,k\ge1$ and suppose $\Delta_{p,k}(0,b)>0$. Let $q$ be the minimum of $\sum_{j=1}^p(|U_j|+|A_j|)$ over histories with $|F|\le k$ and $b\cdot L=1$, and put $P=p(n+m)$. Then
\begin{equation}\label{eq:derivative}
 \Delta_{p,k}(0,b)\ \ge\
 \frac{2^{1-k}q!}{m^k(2P+1)P^q}.
\end{equation}
For fixed $p,k$ on graphs, and fixed $d,k$ at $p=1$ on simplicial complexes, every positive $\Delta_{p,k}(0,b)$ is at least inverse polynomial in $m$, without a degree bound.
\end{proposition}
\begin{proof}
Let $f(t)$ be the unnormalized difference in Eq.~\eqref{eq:leading}. Each history uses at most $P=p(n+m)$ trigonometric factors on this line, so $f$ has frequencies in $[-P,P]$. Differentiating its Fourier expansion at zero gives
\begin{equation}\label{eq:fourierderivative}
 2^{1-k}q!\le |f^{(q)}(0)|
 \le P^q\sum_{\nu=-P}^P|\widehat f(\nu)|
 \le (2P+1)P^q m^k\Delta_{p,k}(0,b).
\end{equation}
The first inequality uses the positive integer sum in Eq.~\eqref{eq:leading}, and the last uses $|\widehat f(\nu)|\le\|f\|_\infty$. This proves Eq.~\eqref{eq:derivative}. Facets in no top cell can be dropped, so $n\le rm$.

On graphs the cycle construction in Theorem~\ref{thm:graphs} uses at most $2(2p+1)k$ selections and toggles. For simplices at one layer, partition a detecting selection into the groups of Section~\secref{sec:algorithms}. Each group vanishes on exterior rows. For each, record its interior boundary and its pairing with $b$ in one binary vector. Express the sum of these vectors using a linearly independent subset. Keeping the corresponding groups preserves both boundary and odd pairing, and bounds $q$ in terms of $d,k$ since both vector length and group size are bounded.
\end{proof}

For arbitrary targets the leading contributions may cancel. At the first order where the moments differ, their Fourier coefficients give another way to bound the gap.

\begin{theorem}\label{thm:firstscale}
Fix a depth $p$ and let $k$ be the least order at which the moment functions of $b$ and $b'$ differ. Then
\begin{equation}\label{eq:firstscale}
 \frac{2k!}{(2m)^k}\,2^{-p(n+m)}
 \ \le\ \Delta_{p,k}(b,b')\ \le\ 2^{1-k}.
\end{equation}
In particular, at fixed depth and arity a first differing order of $\Theta(m)$ gives a difference of $\exp[-\Theta(m)]$.
\end{theorem}
\begin{proof}
Necessarily $k\le m$, by interpolation on the integer cost spectrum. In the expansion of Section~\secref{sec:expansion}, $a_{j,F}$ depends only on $j$ and $|F|$ by permutation symmetry of the words. Thus the moments are triangular linear combinations of the sums of $\chi_b(F)\mean{Z_{\partial F}}$ at each fixed size $|F|$, with diagonal entries $j!/2^j$. The sums over seeds of each size below $k$ therefore agree for the two targets. At order $k$ we obtain
\begin{equation}\label{eq:firstterms}
 M_{p,k}(b)-M_{p,k}(b')
 =\frac{k!}{2^k}\sum_{|F|=k}
 \left(\chi_b(F)\mean{Z_{\partial F}}_{b}
     -\chi_{b'}(F)\mean{Z_{\partial F}}_{b'}\right).
\end{equation}
The subscripts specify the target of the state in Eq.~\eqref{eq:state}, at the same angles on both sides. Each signed expectation has modulus at most one, so the normalized difference is at most $2k!\binom mk/(2m)^k\le2^{1-k}$.

For the lower bound, expand each product by the propagation rules in the independent variables $2\beta_j,\gamma_j$. Each history uses at most $p(n+m)$ sine and cosine factors. Their Fourier coefficients, including the phases $\mathrm{i}$ and $-\mathrm{i}$ appearing with the sines, are signed halves. Target signs differ by zero or by $\pm2$. Hence the Fourier coefficients of the sum in Eq.~\eqref{eq:firstterms}, before multiplication by $k!/2^k$, lie in $2^{1-p(n+m)}\mathbb Z$. At least one is nonzero. Its modulus is bounded by the supremum norm of the sum, giving
\begin{equation}\label{eq:fouriergrid}
 m^k\Delta_{p,k}(b,b')\ge\frac{k!}{2^k}\,2^{1-p(n+m)}.
\end{equation}
Dividing by $m^k$ proves the lower bound in Eq.~\eqref{eq:firstscale}. Dropping unused qubits and using $k!\ge(k/e)^k$ gives the final assertion.
\end{proof}

\begin{proposition}\label{prop:bounded}
Fix $d,p$ and a facet degree bound. At the first detecting order $k$ for $[b]\ne0$, let $H_k$ count the size-$k$ seeds admitting an oddly paired history. There is a constant $K>1$ depending only on these bounds such that
\begin{equation}\label{eq:seedgap}
 K^{-k}\frac{2k!H_k}{(2m)^k}
 \ \le\ \Delta_{p,k}(0,b)\ \le\ \frac{2k!H_k}{(2m)^k},
 \qquad 1\le H_k\le mK^k.
\end{equation}
Consequently for $k\ge2$,
\begin{equation}\label{eq:gapscale}
 -\log\Delta_{p,k}(0,b)=\Theta\!\left(k\bigl(1+\log(m/k)\bigr)\right).
\end{equation}
\end{proposition}
\begin{proof}
Theorem~\ref{thm:reach} restricts the difference to the $H_k$ seeds admitting an oddly paired history. Each signed Pauli expectation has modulus at most one, giving the upper bound in Eq.~\eqref{eq:seedgap}.

For the lower bound, restrict the moment difference to $2\beta_j=t,\ \gamma_j=-t$ and evaluate the resulting trigonometric polynomial at $t=-\mathrm{i}$. Every oddly paired history now has positive weight, with factors $\sinh 1,\cosh 1>1$. At fixed depth and bounded degree the radius-$p$ balls around the seed together contain $O(k)$ cells. The polynomial therefore has degree at most $Ck$. Bounding each Fourier coefficient by the supremum over real $t$ gives
\begin{equation}\label{eq:imaginary}
 \frac{2k!H_k}{(2m)^k}
 \le \left.\frac{M_{p,k}(0)-M_{p,k}(b)}{m^k}\right|_{t=-\mathrm{i}}
 \le (2Ck+1)e^{Ck}\Delta_{p,k}(0,b).
\end{equation}
Absorbing the last prefactor into $K^k$ proves the lower bound in Eq.~\eqref{eq:seedgap}.

A minimal detecting seed must be connected in the graph joining cells of adjacency distance at most $2p+1$. Otherwise the radius-$p$ neighborhoods of its components are disjoint and share no facet. The history splits, and the terminal cycle from one proper subset of the seed already pairs oddly with $b$. This graph has bounded degree. A traversal of a spanning tree from a specified root takes $2(k-1)$ steps, giving $H_k\le mK^k$ after increasing $K$.

Taking logarithms in Eq.~\eqref{eq:seedgap} and using $(k/e)^k\le k!\le k^k$ gives
\begin{equation}\label{eq:loggap}
 k\log(m/k)-\log m-O(k)
 \ \le\ -\log\Delta_{p,k}(0,b)\ \le\ k\log(m/k)+O(k).
\end{equation}
For $k\ge2$, the left side is at least $(k/2)\log(m/k)-O(k)$ since $\log m=\log(m/k)+\log k$. The bound $-\log\Delta_{p,k}(0,b)\ge(k-1)\log 2$ from Eq.~\eqref{eq:firstscale} absorbs the $O(k)$ loss, proving Eq.~\eqref{eq:gapscale}.
\end{proof}

\subsection{An exponentially small second-moment difference}

\begin{theorem}\label{thm:twosquares}
For each sufficiently large odd integer $\ell$ there are two square complexes, each with a unique nonzero top cycle of size $2+8\ell$. For a target $b$ odd on this cycle the first detecting order at depth one is two in both cases. Their respective differences are
\begin{equation}\label{eq:twogaps}
 \begin{array}{c@{\qquad}c}
 m=2+8\ell & \Delta_{1,2}(0,b)=m^{-2},\\[2pt]
 m=2+16\ell & \Delta_{1,2}(0,b)=m^{-2}2^{-8\ell}.
 \end{array}
\end{equation}
\end{theorem}
\begin{proof}
Map an exterior $4\ell$-cycle onto the boundaries of two disjoint squares by reduction modulo four. Join each exterior edge to both images by pages matching the endpoints. The two base stars are disjoint, consecutive pages in a strip meet along a radial edge, and pages on disjoint exterior edges meet only in the base. For the second complex add $\ell$ squares per base edge with all remaining vertices private. Private squares cannot occur in a cycle. Radial rows force one bit per strip and exterior rows equate the bits. Since $\ell$ is odd, taking the strips forces both base squares, giving the unique nonzero cycle $L$.

For $|F|\le2$, a history with $b\cdot(F+A)=1$ must have $F+A=L$. If $U$ missed a base edge, we would have $\ell\le |F|+2|U|\le18$, since all other edges on its pages have degree two. Thus for $\ell>18$ all eight base edges are toggled. Only the two original squares cover them with $|F|\le2$. Both are inactive, so $A$ consists precisely of the pages.

This unique history has prefactor $2^{-2}\cdot2!\cdot2=1$. In the second complex $8\ell$ pages are selected and $8\ell$ active private squares are not, giving the absolute normalized difference
\begin{equation}\label{eq:privategap}
 m^{-2}|\sin2\beta|^8|\sin\gamma\cos\gamma|^{8\ell}.
\end{equation}
Since $\max_\gamma|\sin\gamma\cos\gamma|=1/2$, Eq.~\eqref{eq:privategap} gives the second value in Eq.~\eqref{eq:twogaps}. Without the private squares the cosine factor disappears and both sines can attain one. Proposition~\ref{prop:first} excludes detection by the mean.
\end{proof}

\subsection{Moment differences and the cost distribution}

Both second moments in Theorem~\ref{thm:twosquares} are tractable by Theorem~\ref{thm:complexity}. The extra squares change only the weight of the detecting history. A different construction makes all normalized moments exponentially close while forcing the costs to have opposite parities.

\begin{proposition}\label{prop:laws}
For each fixed depth $p$, there are bounded-degree square complexes and two targets $b,b'$ whose measured costs have disjoint supports at all angles, although $\sup_{k\ge1}\Delta_{p,k}(b,b')\le \exp(-c_p m)$ for some $c_p>0$.
\end{proposition}
\begin{proof}
Take the disjoint union of a square torus with $N$ faces and $N$ cube boundaries. On each cube boundary set both targets to one on the same single face and zero elsewhere. On the torus set $b$ to zero and $b'$ to one on a single face and zero elsewhere. Since every edge has degree two, $|\delta x+b|\equiv |b|\pmod2$, and likewise for $b'$. The two costs thus have opposite parities for all assignments.

Covering the torus requires at least $N/B_p$ centers. Below this order the moments agree by Proposition~\ref{prop:cover} and Theorem~\ref{thm:reach}. Each cube boundary forces a violation, so both normalized moments lie in $[0,(6/7)^k]$ since $m=7N$. Hence
\begin{equation}\label{eq:lawgap}
 \sup_{k\ge1}\Delta_{p,k}(b,b')
 \le (6/7)^{N/B_p}
 =\exp\!\left(-\frac{\log(7/6)}{7B_p}\,m\right).
\end{equation}
The dual graph has degree at most four, so $B_p$ is bounded in terms of $p$ alone.
\end{proof}

\section{Equal cost spectra and different mixers}\label{sec:mixers}

Two costs are isospectral if every cost value occurs on the same number of strings. Such spectra have been used to compare classical Ising models and their quantum dynamics~\cite{Vinci2014,GonzalezIzquierdo2020}. In QAOA the relevant symmetries must also preserve the initial state and the mixer~\cite{Shaydulin2021}. The Grover mixer $B_{\mathrm G}=\ket{+}^{\otimes n}\bra{+}^{\otimes n}$ is invariant under every permutation of the computational basis~\cite{Bartschi2020,Headley2023,Bridi2024}. Any permutation matching two isospectral costs therefore carries one state to the other at every layer, so their measured cost distributions coincide.

Cycle-space formulas for the Grover mixer on graphs can involve cycles of arbitrary length even at one layer~\cite{Ng2024}. For the transverse-field mixer, reachability restricts which cycles contribute. We use this restriction to distinguish two isospectral targets on the same complex.

\begin{proposition}\label{prop:tori}
There is a connected square complex with two isospectral targets for which the transverse-field QAOA mean first differs at depth ten. At depth one their first differing moment has order twenty.
\end{proposition}
\begin{proof}
Glue square tori $D_1,D_2$ of sizes $10\times10$ and $4\times25$ along one edge. Let $b_i$ be one on a single face of $D_i$ and zero elsewhere. We also write $D_i$ for the sum of its faces over $\F$. Deleting the edge dual to the common edge leaves each dual graph connected. Thus cycles are constant on each torus, with both constants free at the common edge. By duality,
\begin{equation}\label{eq:toriparity}
 \im\delta=(\ker\partial)^\perp
 =\{y\in C^2(X;\F):y\cdot D_1=y\cdot D_2=0\}.
\end{equation}
Each attainable vector $\delta x+b_i$ has the same number of preimages, and exchanging the two blocks of 100 coordinates exchanges their parity requirements without changing weight. This proves isospectrality by Eq.~\eqref{eq:classical}.

Let $\rho_p(D_i)$ denote the covering number of the dual graph of $D_i$ before gluing. A history ending at $D_i$ needs at least $\rho_p(D_i)$ measured squares. Excursions through the other torus cannot shorten distances, since the two faces at the common edge in $D_i$ are adjacent. Moving any outside center to either face preserves coverage of $D_i$. Conversely, Proposition~\ref{prop:cover} applies to each torus separately. The cycles $0$ and $D_1+D_2$ have the same sign for both targets. Thus whenever $\rho_p(D_1)<\rho_p(D_2)$ the first differing order is $\rho_p(D_1)$. At that order only $D_1$ can contribute to the difference, so the leading terms have the same phase as in the proof of Theorem~\ref{thm:reach}.

The two dual graphs are Cartesian products of cycles and have radii $5+5=10$ and $2+12=14$. This proves the mean assertion. At depth one each ball contains five of the $100$ vertices, so a cover by twenty balls must be a partition. Such a partition exists on a Cartesian product of two cycles exactly when both lengths are divisible by five~\cite{Masters1996}. Hence $\rho_1(D_1)=20<\rho_1(D_2)$.
\end{proof}

\section{Discussion}\label{sec:discussion}

The complexity of the seventh moment at one layer remains open on three-dimensional cubical complexes. The algorithm for six measured cubes exploits restrictions on how the local parity equations interact. The reduction for eight cubes forces a unique mixer choice. Do seven cubes suffice to encode a hard counting problem, or does the weighted sum still admit a polynomial-time decomposition?

A second question is to characterize the complexes on which a cover by radius-$p$ balls suffices for reachability even when some facets have degree greater than two. For isospectral targets, Proposition~\ref{prop:tori} distinguishes the moment functions at common angles. It remains to determine when their maxima also differ if the angles are optimized independently.

\paragraph{AI disclosure.}
We used OpenAI's GPT-6.3 Astra extensively to develop and check the counting reductions and cohomological arguments, conduct the literature search, and prepare the manuscript. We take full responsibility for the results and their presentation.

\appendix
\section{Hardness of the eighth moment in dimensions three and higher}\label{app:higher}

\begin{theorem}\label{thm:eight}
For every fixed $d\ge 3$, exact evaluation of $M_{1,8}(\mathbf1)$ on cubical $d$-complexes is $\shP$-hard under polynomial-time Turing reductions. This holds at every fixed pair of angles with algebraic trigonometric data satisfying $\sin 2\beta\ne 0$, $\sin\gamma\cos\gamma\ne 0$ and $|\tan\gamma|\ne 1$.
\end{theorem}

\begin{proof}
Long paths encode even subgraphs of $G$ from Lemma~\ref{lem:even}. Every nonempty even subgraph forces the same eight measured cubes, and an auxiliary path forces $U=\partial F$.

\paragraph{The complex.}
Let $Q=[0,1]^{d-1}$ have $q=2(d-1)$ facets. For $P_0=ua$, $P_1=uba$ and $P_2=uca$, set $H=P_0\cup P_1\cup P_2$. The base is the disjoint union of $H$ and three edges $R_0,R_1,R_2$ on six new vertices. Each base edge $h$ gives a cube $h\times Q$. Let $D$ consist of all lateral facets $h\times f$, with $f$ a facet of $Q$, and the six caps $v\times Q$ at endpoints of the $R_i$. The eight cubes have total boundary
\begin{equation}\label{eq:baseboundary}
S_0=D\cup\{u\times Q,a\times Q\},\qquad |S_0|=8q+8.
\end{equation}

Label the edge colors of $G$ by $0,1,2$. Fix odd $\ell$ with $3\ell>8+80d$. Form the outer graph by replacing each edge by $15\ell$ steps from left to right and adjoining a disjoint three-step auxiliary path. For color $i$, assign two oriented base edges to each step according to the lists
\begin{equation}\label{eq:walks}
 (P_i P_{i+1}P_{i+2})^{3\ell},
 \qquad
 (R_i R_{i+1}R_{i+2})^{5\ell},
\end{equation}
with indices modulo three. Start at $u$ and traverse each $P_j$ from the current endpoint to the other. The walk ends at $a$ and has length $(1+2+2)3\ell=15\ell$, equal to the length of the second list. Fix an arbitrary orientation on each $R_j$. On the auxiliary path take the walk $u,a,b,u$ in $H$ and the list $R_0 R_1 R_2$.

For each assignment $xx'\mapsto vv'$ attach a square with cyclically ordered vertices $x,x',v',v$, identifying radial edges $xv$ with the same endpoints. Denote this square complex by $Y$. The two squares on the same outer edge meet exactly along it. At an outer vertex, incident steps use distinct edges of $H$ at a common endpoint and pairwise disjoint $R_j$. Indeed the walks never backtrack, and proper coloring separates their first and last indices. Thus squares on adjacent steps meet at that vertex or a radial edge, and squares on disjoint steps meet only in a base edge or vertex.

Adjoin to $Y\times\partial Q$ the eight base cubes and the prisms $xv\times Q$ over radial edges to the $R_j$ and from the two auxiliary endpoints to $u$. This subcomplex of $Y\times Q$ satisfies the common-face condition. Each step gives $2q$ cubes $\sigma\times f$ and two radial prisms, with two extra prisms on the auxiliary path. The counts $N,N_0$ of nonbase cubes on a replacement path and the auxiliary path, respectively, satisfy
\begin{equation}\label{eq:pathsize}
N=15\ell(2q+2),\qquad N_0=3(2q+2)+2,\qquad m=8+N|E(G)|+N_0 .
\end{equation}

\paragraph{Top cycles.}
For a fixed square $\sigma$, rows $\sigma\times g$ at ridges $g$ of $Q$ equate the $q$ bits on $\sigma\times f$ by connectedness of facet adjacency for $d\ge3$. Rows $xx'\times f$ equate the two squares per step, and rows $xv\times f$ equate each radial prism to the bit of its step. The radial rows toward $H$ impose equality along paths and even parity at vertices of $G$. The rows $x\times Q$ then vanish by the same parity conditions. Thus an even subgraph $J\subseteq E(G)$ and one auxiliary bit $t$ specify all nonbase cubes.

By Eq.~\eqref{eq:walks}, each selected edge contributes $3\ell$ or $5\ell$ times on each facet in $D$. These contributions cancel since $|J|$ is even by bipartiteness. The auxiliary walk therefore forces base bits $t$ on $P_0,P_1,R_0,R_1,R_2$ and zero on $P_2$. The cap rows vanish since $P_0\cup P_1$ is closed, the extra prisms contribute twice at $u$ and the remaining prisms cancel the $R_j$ caps. This gives exactly one cycle per $(J,t)$.

\paragraph{Isolation in the eighth moment.}
In the one-layer expansion write $L=F+A$ for the terminal cycle, where $|F|\le8$, $U\subseteq\partial F$ and $A\subseteq\supp(\delta U)$. For the two cycles with $J=\varnothing$, enumerate all $F,U$, test the unique candidate $A=F+L$, and subtract the resulting contributions. This takes polynomial time for fixed $d$.

For $J\ne\varnothing$ each facet of $D$ meets at least $3\ell$ nonbase cubes in $L$, each with just one facet in $D$. Outside $D$ the cap at $u$ has degree five and all other facets have degree at most three. If $U$ missed a facet of $D$, each corresponding cube would lie in $F$ or meet $U\setminus D$, giving
\begin{equation}\label{eq:toggled}
 3\ell\le |F|+5|U\setminus D|
 \le 8+5(2d)|F|\le 8+80d<3\ell .
\end{equation}
Thus $D\subseteq U$ forces all eight base cubes into $F$. Omitting $j>0$ leaves $qj$ lateral facets for at most $j$ other cubes to cover, at most one per cube.

All $q+2$ facets of each $R_i\times Q$ are toggled, so these cubes are inactive and must occur in $L$. This forces $t=1$. The base cubes in $A$ are exactly the two over $P_2$. Each has $q$ toggled lateral facets, and $c\times Q$ is outside $\partial F$. For both to be active, $u\times Q$ and $a\times Q$ must be toggled. Hence $U=S_0$ as in Eq.~\eqref{eq:baseboundary}.

Conversely, for this choice all cubes outside the base are active, and the active base cubes are precisely those over $P_1$ and $P_2$. Every nonempty even $J$ therefore gives one admissible selection with
\begin{equation}\label{eq:selectedsize}
|\supp(\delta U)|=m-4,\qquad |A|=N_0+2+N|J|.
\end{equation}

\paragraph{Recovery.}
The multiplicity of $F$ in $2^8 C_{\mathbf1}^8$ is $8!$. By Eqs.~\eqref{eq:pathsize} and~\eqref{eq:selectedsize}, both $N$ and $N_0$ are even, so $(-1)^{|F+A|}=1$. Since $|J|$ is even, $N|J|$ is divisible by four and $(-\mathrm{i}\tan\gamma)^{N|J|}=|\tan\gamma|^{N|J|}$. After subtracting the contributions with $J=\varnothing$, the remaining moment is
\begin{equation}\label{eq:recovery}
 \begin{aligned}
 &2^{-8}8!\,(\mathrm{i}\sin 2\beta)^{8q+8}
 (-\mathrm{i}\sin\gamma)^{N_0+2}\\
 &\qquad{}\times(\cos\gamma)^{m-4-(N_0+2)}
 \bigl(E_G(|\tan\gamma|^N)-1\bigr).
 \end{aligned}
\end{equation}
Dividing by the nonzero prefactor and adding one recovers $E_G(z)=\sum_{J\text{ even}}z^{|J|}$ at $z=|\tan\gamma|^N$. This fixed positive algebraic number differs from one, so Lemma~\ref{lem:even} proves the claim.
\end{proof}
\section{Correlators supported on at most 26 squares}\label{app:small}

\begin{proposition}\label{prop:small}
In dimension three, every one-layer correlator supported on at most $26$ squares can be evaluated in polynomial time.
\end{proposition}

For a nonzero correlator, $S$ bounds a three-chain, so $|S|$ and every edge degree in $S$ are even. Fix $U\subseteq S$ and the base rows $H$ of Lemma~\ref{lem:pages}, and omit the fixed coordinates. We classify the links at each exterior vertex. Without trivalent directions it suffices to exclude switches. Otherwise the surrounding squares constrain how labels propagate.

\subsection{The possible links}

At an exterior vertex $x$, each group of pages projects onto a star of base squares centered at the base endpoint of its radial edge. The stars are vertex-disjoint. Their links embed in the link at $x$, forming the exterior link. Let $s$ count the pages through $x$ and $o$ the odd-degree directions counted separately in each star link.

Mark the $2s$ outer edges (those away from the centers) and the $o$ edges from centers in odd-degree directions. A further square contains at most two marks. Three consecutive marks would lie in one star and use two edges of one square, either through its corner opposite the center or along a path from the center to that corner. Let $e_{\ge4}$ count outer edges of degree at least four in $S$. By parity every mark needs one further incidence and each such outer edge needs two more. Thus
\begin{equation}\label{eq:smallcount}
 2s+o+2e_{\ge4}\le 2(|S|-s),
 \qquad\text{or equivalently}\qquad
 2s+\frac{o}{2}+e_{\ge4}\le |S|.
\end{equation}
Since $|S|\le26$, we have $s\le13$. Every opposite square has at least two pages, so the exterior link has at most $\lfloor s/2\rfloor\le6$ edges. Each star link has minimum degree two.

A trivalent direction in a group gives $o\ge2$ and $s\le12$. The exterior link must be a diamond (two triangles sharing an edge), a theta graph with path lengths $1,2,3$ or $2,2,2$, or $K_4$. Indeed, degree four forces two triangles meeting at a vertex, with only even degrees in every subgraph of minimum degree two. Otherwise the degree sum allows two trivalent vertices joined by three paths or four trivalent vertices forming $K_4$. Two cycles joined by a path need seven edges.

If the exterior link has six edges, all multiplicities equal two. At a trivalent direction the other three incidences belong to one group, since none can contribute just one. These two groups need at least five pages each, so $5+5+3>12$ excludes a third. Their links coincide and all opposite rows pair. Two copies of $K_4$ give $2s+o/2=28$, violating Eq.~\eqref{eq:smallcount}. If the link is a diamond, a trivalent group uses all five edges. The other groups cover them with another diamond, both triangles, or one triangle and the outer quadrangle.

Call the two trivalent directions of a diamond or theta graph high and the others low. For an exterior edge $xy$, the pages containing it give the incoming base squares at $y$. Within each group at $x$ these pages share the side square determined by $xy$ and the radial edge. The opposite radial edge determines their group at $y$, and reversing the step recovers the original group. Thus in a trivalent direction paired groups contribute three pages each. In the mixed case the diamond and the two cycles contribute $3,2,2$. If the two high directions at $y$ are adjacent, the second gives an outer edge of an incoming square. This edge has degree at least three in $S$, hence at least four by parity. It determines the original star, and its endpoint nearest the center determines the step.

For a paired six-edge link, $(s,o)=(12,4)$ forces $e_{\ge4}=0$ by Eq.~\eqref{eq:smallcount}. Thus a step in either trivalent direction leads to paired $K_{2,3}$ links. Reversing the step excludes lengths $1,2,3$ and transitions between diamonds and $K_{2,3}$. In the mixed case $e_{\ge4}\ge2$, excluding a triangle and a quadrangle since $2s+o/2+e_{\ge4}\ge24+1+2>26$.

\subsection{Four visits without a trivalent direction}

With only even degrees, each group is a cycle or two triangles sharing at most one vertex. In the latter case two degree-two directions per triangle identify all its labels. Split the side equation accordingly, imposing both pairings if its endpoints disagree. There are at most $\lfloor s/3\rfloor\le4$ visits. By Lemma~\ref{lem:visits} a switch requires three triangles and a quadrangle.

Suppose such a switch occurs. The four groups are distinct. Let the common triangle have directions $i,j,k$, the third triangle $i,j,\ell$ and the quadrangle edges $ik,kj,j\ell,\ell i$. At the neighbors $y,z$ of $x$ along $i,j$, all four groups persist with two incoming squares each. A fifth group would require $5\cdot3>13$ pages and a trivalent group at least $5+3\cdot3>13$. Since the square through $i,j$ still carries three distinct labels, the switch persists, and only the two groups with the repeated label can exchange roles.

At $x,y,z$, equality in Eq.~\eqref{eq:smallcount} forces the $13$ further squares to cover the $26$ outer edges once, two per square. Let $a$ be the quadrangle center at $x$, with neighbors $u,v,w,t$ along $i,j,k,\ell$ and corners $b_{vw},b_{vt}$ opposite $a$ on the squares through $av$. At $y$ the eight incoming squares include those through $au$. Neither square through $av$ belongs to a star there, since only the star centered at $u$ contains $a$. On $a,w,b_{vw},v$ the marks must be $aw,vb_{vw}$, since the marks at $a$ are $aw,at$ and those at $w$ lie on its incoming square. Likewise $vb_{vt}$ is marked.

The edges $vb_{vw},vb_{vt}$ lie entirely outside the incoming vertices. Each new triangle square has three incoming vertices. Only the two new quadrangle squares supply such edges, one each. They meet at the vertex in the direction opposite the incoming one in the link, hence at $v$. At $z$ this vertex is $u$.

If the original quadrangle became a triangle at $z$, its new square would cover both marks together. The new quadrangle squares at $y$ cover them separately outside the original stars, violating unique coverage at $x$. By symmetry the quadrangle stays in the same group at both neighbors. The edge shared by the two distinct triangles still represents the square through $i,j$. Its second direction is the new quadrangle direction. Thus the continuations at the fourth corner traverse $uv$ in opposite orientations, giving two stars centered at $u,v$ sharing $uv$, a contradiction.

\subsection{Filling the boundary circles}

In the next three cases the squares of $S$ outside the specified stars and strips have disjoint simple boundary circles. Pair occurrences of each edge among these squares, leaving one unpaired per boundary edge. Join squares across paired edges.

\begin{lemma}\label{lem:fillings}
For $q$ squares with total boundary length $L$, the graph of these pairings has at least $L/2-q$ tree components. Each tree of $a$ squares fills one boundary circle of length $2a+2$.
\end{lemma}
\begin{proof}
Each graph edge uses two of the $4q-L$ paired occurrences. Only trees contribute positively to the vertex count minus the edge count, so
\begin{equation}\label{eq:treecount}
 \#\{\text{tree components}\}\ge q-\frac{4q-L}{2}=\frac L2-q .
\end{equation}
Gluing only along paired edges, each tree forms a disk by successive leaf attachments. Its $4a-2(a-1)=2a+2$ unpaired edges are distinct, so they trace one of the disjoint circles exactly once. In particular, four-cycles and hexagons filled by trees require one and two squares, respectively.
\end{proof}

\subsection{Two copies of \texorpdfstring{$K_{2,3}$}{K2,3}}

Let $a$ have high neighbors $h,k$, low neighbors $p_j$ and opposite corners $z_{hj},z_{kj}$ for $1\le j\le3$. Use primes for the other star, aligning directions by projection. Since $(s,o)=(12,4)$, each further square covers two marks and every mark is covered once.

A step in the common direction of $h,h'$ adds squares $h,z_{hj},b_j,t$ in cyclic order, with $t$ the next high neighbor and $b_j,t$ outside the two stars of incoming squares. Besides $hz_{hj}$ only $b_jt$ can be marked, since $ht$ is unmarked and the other mark at $z_{hj}$ belongs to the same old square. Only $k,k'$ outside the incoming stars have three available marked neighbors. Thus $t\in\{k,k'\}$, with the $b_j$ its three private corners. The other group uses the other endpoint. Unique coverage makes these matches reciprocal.

These $18$ squares, called walls, lie three per edge along a hexagon or two triangles on $a,h,k,a',h',k'$. Their opposite edges form a three-sheeted cover on $18$ distinct low vertices. The remaining eight squares fill the high and low circles of total length $24$. Lemma~\ref{lem:fillings} gives at least $24/2-8=4$ trees. Their perimeters are even and divisible by three by the covering property. Thus all eight squares fill four hexagons, one high and three low mapping bijectively to it. Each disk diagonal joins vertices on the same circle.

Binary side equations identify the neighboring walls with the disk sector at each low vertex. At a high vertex they pair walls across edges to the low circles and pair the disk sector internally. A high edge needs two or more incident pieces, including a wall. Every group therefore sees three consecutive high vertices, so at most two groups fit. A high disk page and its opposite partner would need $4+3>6$ high vertices. Hence opposite rows pair and trivalent side rows use the three walls.

Each strip of six walls with its low disk forms a disk. Its binary equations lift a single copy from any specified page. Indeed, a fixed radial edge determines the next side square, so continuation around each interior vertex returns to that edge. A connected covering of a disk is trivial~\cite{Hatcher2002}. Thus continuation around the high hexagon closes after six steps. This bounds both lifted hexagons and their attached disks at a paired trivalent occurrence. At each projected low corner the two wall groups use all six high vertices, forcing disk partners into those groups. This bounded component is closed under all rows outside $H$.

\subsection{Two groups with diamond links}

Both groups still have diamond links after a step in either trivalent direction. Here $(s,o)=(10,4)$ and the two directions in each group force $e_{\ge4}\ge4$. Equality in Eq.~\eqref{eq:smallcount} gives four outer edges of degree four, one further incidence per other mark and two marks per further square. Call the common endpoint of adjacent marks on such a square a pivot. Only high or low neighbors qualify, since at centers and opposite corners both marks belong to one old square.

At $a$ denote the high neighbors by $h,k$, the low neighbors by $p,q$, the corner opposite $a$ on the central square through $h,k$ by $c$, and the others by $z_{hp},z_{hq},z_{kp},z_{kq}$. Again use primes for the other star. The next diamond at $h$ adds two squares pairing the degree-four outer edge with each other outer edge. These exhaust pivot $h$, since $ah$ cannot accompany an outer mark. The same holds for every high neighbor.

\paragraph{The central square is unchanged along both trivalent directions.}
Suppose the central square changes at $h$. Label the degree-four outer edge $hz$, where $z=z_{hp}$. The new corners $Q,N$ opposite $h$ are distinct and outside the incoming stars at $h,h'$. Since $zp$ has degree two, the next high edge at $z$ is $zQ$ or $zN$, say $zQ$. Each of the marks $zh,zp$ occurs in at most one of the four squares on $zQ$. Thus at least two have $z$ opposite a pivot joined to $Q$ by a mark. These pivots differ since distinct squares cannot share opposite vertices.

Outside the incoming stars at $h,h'$, only $z_{k\ell},z'_{k\ell}$ for $\ell=p,q$ have two possible pivots as marked neighbors. If $Q=z_{k\ell}$, the pivots are $k,\ell$. For $\ell=p$, $z$ is already a marked neighbor of $p$, so cannot be opposite it. For $\ell=q$, the required edge from $z$ to $z_{hq}$ would join opposite corners of the new square at $h$ through these marks. Thus $Q=z'_{k\ell}$ with pivots $k',\ell'$.

The diamond at $z$ forces a square through the unmarked edges $zQ,zN$, with $z$ opposite its pivot. Pivot $\ell'$ would put $N=z'_{h\ell}$ in the incoming star at $h'$. Thus $k'$ is the pivot and $Q,N$ its two low private corners. Using both low marks at $k'$ forces one to have degree four, hence a change there. Matching the projected diamonds forces changes at $h'$ and $k$.

Each change needs a low pivot opposite its own $z$, exhausting all four low pivots with two marks each. None of the low or high pivots has $c$ opposite it. Yet the further squares at $h,k$ on the two marks at $c$ give distinct unmarked edges from $c$ to low private corners of different indices in the other star. Covering either edge again requires an exhausted mark at $c$ or a pivot opposite $c$, contradicting parity.

\paragraph{Closure around the central square.}
The central squares project onto the same square with paired diamonds at every corner. At each high endpoint two squares continue the two walls to the next edge. Both continuations reach the same central radial edge at the far corner, where low directions pair the walls. Their labels sum to the nonzero central label, so they differ and match individually around the square.

The incoming stars at $h,h'$ exclude all old vertices except the low private corners of $k,k'$, excluded in turn at $k,k'$. Thus both new outer vertices above each far corner lie outside both original stars. Disjointness and the direction bijection there make all four distinct. Two central squares and sixteen walls leave six disjoint four-cycles, two central and four outer. The remaining eight squares give at least $24/2-8=4$ single-square trees by Lemma~\ref{lem:fillings}. These fill the outer circles, since both central squares are present. Each of the last four squares meets each central square in at most one edge, so covering the eight central edges uses all their vertices.

Paired diamonds exhaust the projected central corners. At each projected outer corner both wall groups see three vertices of their respective central circles, excluding another wall or a square joining the circles. Binary side equations force the walls of any outer disk page, confining opposite partners to these two strips and closing a bounded component.

\subsection{One diamond and two triangles}

In the projected link the triangles share the diamond's central edge, giving a triple opposite square and four pairs. Following the two trivalent directions around this square preserves all three groups at each corner. Denote its base squares by $D,T_1,T_2$, with $D$ in the diamond group.

Four strips of four walls surround them, two at $D$ and one per $T_i$. Each two-edge path in the diamond pairs across its middle direction and projects onto the corresponding path in one triangle. The page over $T_i$ fixes this pairing around the square. Let $b_1,b_2$ label the two strip pairs. By the pairings and the triple opposite row, the three distinct nonzero labels over $T_1,T_2,D$ are, in order,
\begin{equation}\label{eq:triple}
 (b_1,b_2,b_1+b_2)=b_1(1,0,1)+b_2(0,1,1).
\end{equation}
The three base squares and four outer circles have $28$ distinct vertices. Each corner appears at three or more of the four projected corners, so any two appear together. The direction bijection and strict intersection separate vertices within stars, and the stars are disjoint. The $19$ squares leave the circle of $D$ and four outer circles. At most $26-19=7$ squares remain, so Lemma~\ref{lem:fillings} gives at least $20/2-7=3$ single-square trees on outer circles. Each edge of $D$ needs a distinct square, so exactly three outer circles are filled.

Each remaining square meets $D$ in one edge. Its two remaining vertices must cover one edge of the last outer circle. At each vertex of $D$ the two incident squares pair along their edge to that circle, forming an annulus. No such edge belongs to a wall joining the circles, since the squares would also share the incident edge of $D$.

At least one matched pair of strips ends in two single-square disks. The perimeter equations force their pages, whose images coincide since they share two adjacent edges. At each projected outer corner these groups each see three vertices of their respective base squares. In fact, every group sees at least three vertices of one of $D,T_1,T_2$. Perimeter equations force walls at outer vertices, and at a vertex of $D$ any annulus sector requires a wall or the page over $D$. Thus at most three groups fit. The two disk labels cancel, excluding a third page on their image. Both wall pairs likewise exhaust their rows, leaving no partner for another group.

Let the pair ending in two disks have label $b_1$. Its walls, disks and the pages over $T_1,D$ meet the rest only through Eq.~\eqref{eq:triple}, since the four side rows at $D$ and the triple opposite row reduce to that equation. To sum over this pair, let $f(u)$ tabulate the weights of these strips, their disks and the page over $T_1$ at $b_1=u$, and $g(v)$ those of the page over $D$ at homogeneous bit $v$, including affine offsets. Eliminating $b_1$ gives the unary weight
\begin{equation}\label{eq:unary}
 \sum_{u\in\F}f(u)*g(u+b_2)
 = f(0)*g(b_2)+f(1)*g(1+b_2),
\end{equation}
where $*$ combines parities on $H$ as in Eq.~\eqref{eq:convolution}. Continuation around the strips recovers the original triple square from the eliminated pages, so the eliminations have disjoint interiors.

\subsection{Summation}

Sum paired trivalent components separately. At mixed occurrences the remaining opposite rows at the four central corners are binary, and the removed outer corners contain no other pages. Thus no surviving relation on three or four distinct labels reaches a modified corner. Elsewhere, switches are excluded, so Lemma~\ref{lem:visits} confines each such relation to a block of bounded nullity. All other rows identify labels. The replacements hold on the homogeneous kernel and imply the original rows. Summing with affine offsets and convolving parities on $H$ as in Lemma~\ref{lem:pages} proves Proposition~\ref{prop:small}.
\section{Straight chains and isolated cubes}\label{app:chains}

Suppose the six measured cubes have at most four joins and no square belongs to three of them. Gluing only along joins gives connected pieces. We assume that the two exposed squares at each lifted edge cancel separately in every physical side row on the homogeneous kernel. We treat partitions into singletons and adjacent pairs, and a straight four-cube chain with two singletons. Isolation refers only to joins.

\subsection{Copies of the boundary}

A straight chain of length $\ell$, including $\ell=1,2$, has the boundary of $[0,\ell]\times[0,1]^2$ with its integer subdivision. The four-cycles at integer levels are rings. Successive rings bound a slab of four lateral squares, and caps close the ends of the chain. Edges along and between rings are angular and longitudinal, respectively.

By Lemma~\ref{lem:pages}, each remaining page has a unique partner of equal label across each side in its piece. Gluing partners gives a covering of the boundary, since continuation around a vertex link returns to the unique page over the starting square at that exterior vertex. The boundary is a sphere, so each connected covering is a copy with one bit~\cite{Hatcher2002}. We project each copy onto its opposite squares in the exterior.

At a common exterior vertex, visits from one piece have vertex-disjoint square stars in its separated boundary. Visits at distinct physical centers share no base vertex by Lemma~\ref{lem:pages}(a). For equal centers, a shared square contradicts page uniqueness, and a shared diagonal vertex determines such a square and cannot be a neighbor. A shared neighbor would give two lifts there of one edge direction. Yet at most two cubes meet there, and their joining square contains every shared edge.

A visit at level $i$ uses at least three vertices per level in $[i-1,i+1]\cap[0,\ell]$. Simultaneous visits from one piece thus have disjoint level intervals. At a given exterior vertex, a singleton or pair admits at most one visit across all its copies. Thus each copy projects injectively on vertices. For $\ell\le4$ all interior positions across copies have distinct images, since two three-level intervals intersect. Successive rings always have eight distinct images.

In the exterior link an end visit gives a triangle and an interior visit a quadrangle. A triangle determines a singleton shell. Its three directions fix the incident squares, and square uniqueness at the neighboring vertices gives the rest. If a slab missing one cap and a complete unit shell have the same direction triple at a corner, they agree on the five squares and the boundary of the missing cap. If the corner lies on the missing cap, the two incident lateral squares determine the opposite cap, then the remaining laterals at its corners. Otherwise the three incident squares determine the remaining laterals directly.

\subsection{At most one pair}

If there is a pair, insert its middle cap twice with the same bit, using a formal square if necessary. This gives two unit shells without changing the equations. Group shells with identical exterior images and sum their bits in $\F$. Distinct groups at a vertex give distinct triangles, since the only possibly incomplete shells there belong to one pair copy and have different direction triples. By square parity, including both copies of any formal cap, the group sums give a binary $2$-cycle on at most six triangles of directions.

\begin{lemma}\label{lem:sixtriangles}
The space of binary $2$-cycles supported on at most six given triangles has dimension at most one.
\end{lemma}
\begin{proof}
Each triangle in a nonempty cycle needs three distinct neighbors to cover its edges. At size four the neighbors must also meet pairwise along edges, giving a tetrahedron boundary. If $A,B$ were independent cycles, each triangle in their union occurs twice among $A,B,A+B$, so
\begin{equation}\label{eq:trianglecount}
 12\le |A|+|B|+|A+B|=2|A\cup B|\le12.
\end{equation}
Thus $A,B$ are distinct tetrahedron boundaries sharing two triangles, impossible since two triangles determine the tetrahedron.
\end{proof}

By Lemma~\ref{lem:sixtriangles}, all nonzero group sums at a vertex agree as linear forms. Connect nonzero groups sharing a vertex. The resulting equalities and vanishing group sums suffice for square parity. Indeed a kernel vector taking the value one on a component witnesses even parity on each of its squares, which no other nonzero component meets. When a pair is present, its two groups meet at the middle ring. Sum the pair and singleton bits conditional on both group sums, leaving at most a unary weight on the component bit. Treat singleton-only groups likewise, recording the parities on $H$ as in Lemma~\ref{lem:pages}.

\subsection{Two or three pairs}

Three pairs give at most three visits, so Lemma~\ref{lem:visits} applies without a switch. Two pairs and two singletons give at most four. By the same lemma a switch splits a quadrangle along a diagonal. The two unrepeated labels trace a common quadrangle if both pairs contribute quadrangles and a common triangle otherwise. Along both directions at the diagonal's endpoints, called seam directions, all four visits continue with the same repeated label and the reverse direction on the seam.

For a common quadrangle both singletons carry the repeated label. They stay triangular along either seam direction, so both pairs stay interior. The seam therefore follows both middle rings, identifying the rings and their lateral slabs. Each singleton follows one slab since the diagonal joins the angular directions. The five-square observation identifies the end caps too, so each pair has the exterior sum of both singletons. The triple equation equates the common singleton bit to the sum of the pair bits. Listing the pairs first, the allowed changes are
\begin{equation}\label{eq:pairflips}
 (u,v,u+v,u+v)
 =u(1,0,1,1)+v(0,1,1,1),\qquad u,v\in\F.
\end{equation}
Each generator flips one pair and both singletons, preserving every row outside $H$ by the shell equality. Thus we can sum this group separately.

For a common triangle, follow a fixed triple of distinct labels across their common squares as in Lemma~\ref{lem:visits}. At a switch the quadrangle carrying the repeated label belongs to a pair, so an unrepeated visit is a singleton. Away from switches the triple also requires a singleton, as there are only two pairs. At every corner the link edges carrying all three labels therefore form a triangle. Across each edge the two incident squares determine the third at the next corner by square uniqueness. Hence the common surface follows the entire singleton shell.

The seams have degree two at their vertices, forming disjoint simple cycles on this cube. There are at most two, necessarily opposite square boundaries if both occur. Each label that never switches follows the whole shell as one copy and hence belongs to a singleton. If at most one label switches, flipping the two complete singletons together preserves all rows outside $H$. Summing them subject to the triple equation leaves at most a unary weight on the third label.

If two different labels switch, the two unrepeated visits at either seam cannot both be singletons, as neither would ever switch. They are the common singleton and a terminal visit of a pair. The repeated label belongs to the other pair at its interior ring and to a singleton. These roles persist around the seam, which therefore follows a ring of each pair.

The interior pair has one slab on the common cube and one on its repeated singleton. The four lateral faces of each slab identify its shell by the five-square observation after doubling the middle cap. The opposite seam does the same for the other pair. Flipping either pair with its repeated singleton and the common singleton preserves every row outside $H$. These independent flips exhaust the triple equation's solutions and isolate the group. Lemma~\ref{lem:visits} handles the remaining rows.

\subsection{Four cubes and two singletons}

Write $D,X,Y,Z,E$ for the successive rings of a copy of the four-cube chain carrying bit $a$. Index the vertices of each ring by $j\in\mathbb Z/4\mathbb Z$, matching indices longitudinally, and let angular edge $j$ join $j,j+1$. At $Y$ a second chain visit is impossible, so two distinct singleton triangles must balance the quadrangle. Each has an edge outside the other and hence label $a$. They split the quadrangle along a diagonal. We call the split axial if each triangle takes the two lateral squares on one side of $Y$, and transverse if each takes the two squares at one angular edge. The split persists around $Y$ since the squares at an angular edge stay together or separate at both endpoints.

In the transverse case the singleton at edge $j$ takes the squares of $XY,YZ$ there. At $Y_j$ parity forces neighboring singletons to share their third square $(X_j,Y_j,Z_j,T_j)$, with vertices in cyclic order. Write $T$ for the fourth vertices. Each shell then consists of columns $j,j+1$ of $X,Y,Z,T$. A singleton copy cannot serve two edges or two middle rings, since it would need at least nine distinct interior vertices. At $X_j,Z_j$ both singleton visits are exhausted, and at most one additional chain end fits. Summing the edge equations cancels the chain quadrangle and the two singleton triangles with label $a$, forcing the extra end label to vanish. At $X_j$ the $XY$ squares and both occurrences of the third square cancel. The remaining chain squares must coincide with the $XT$ squares, giving $D_j=T_j$ and likewise $E_j=T_j$. The end caps therefore coincide, so the group has zero exterior sum for either bit $a$.

In the axial case each singleton follows a whole slab, whose four lateral squares determine both caps by square uniqueness. Adding the singleton partners of $XY,YZ$ cancels both $Y$ caps and supplies the $X,Z$ caps, leaving the shells $DX,ZE$ with label $a$. At $X_j$ there is room for at most one further chain visit (an end at level four) and one singleton. Thus at most three triangles with nonzero labels must balance. Since each triangle has three edges, summing the edge equations shows that the labels sum to zero. If there are two triangles, the edge equations force them to coincide. If there are three, the first two labels are independent, so substituting their sum for the third again forces all three triangles to coincide at the corner of $DX$.

An additional end must therefore have its cap on $X$. Since interior positions have distinct images, its interior longitudinal neighbor cannot be $X_{j-1}$ or $X_{j+1}$ and must be $D_j$. Repeating around $X$ gives the reversed end shell on $DX$. Its middle ring cannot be transverse, which would exclude the original end visit at $D$. An additional singleton must also occupy the whole shell $DX$. It cannot be a middle partner of another copy, whose interior vertices avoid $X$. The same argument applies at $Z$.

Each shell admits at most two chain ends, whose interior rings use four disjoint vertices apiece among eight, and at most one singleton. Joining the two ends in each shared shell gives a graph of maximum degree two on the chain copies. Shell parity sets the singleton bit to the sum of the incident bits, or forces that sum to zero without a singleton. At a path endpoint the sum is the lone incident bit.

For consecutive bits $u,v$ along a path, form the weight table $g(u,v)$ from the new copy's weight at $v$. If the shell includes a singleton, convolve this table with the singleton's table at bit $u+v$. Otherwise set $g(u,v)=0$ for $u\ne v$. Both tables include the original affine offsets. If $f(u)$ is the accumulated weight ending at $u$, the next table is
\begin{equation}\label{eq:pathsum}
 v\longmapsto\sum_{u\in\F} f(u)*g(u,v),
\end{equation}
with convolution on $H$ as in Eq.~\eqref{eq:convolution}. For a cycle, fix the initial bit and apply only the closing shell factor before summing it out, counting the initial copy once. This includes loops and parallel edges.

Any remaining singleton copies pair on identical shells, since at most two meet at a vertex and a corner determines the shell. The resulting equations suffice because whole shells cancel in every opposite row and the side partners give zero side sums. Combining the tables of parities on $H$ as in Lemma~\ref{lem:pages} completes the evaluation.
\section{Separate cancellation along the boundary of the measured cubes}\label{app:separate}

We treat the remaining partitions under the assumptions of Appendix~\secref{app:chains}. In the union formed by gluing only along joins, the cubes around an edge form intervals or circles. Separate cancellation means that the two exposed squares of each interval cancel in the physical side row on the homogeneous kernel.

\subsection{Visits to one piece}\label{sec:piecevisits}

Each piece has at most five cubes. At a vertex with $h$ cubes and $j$ joins, the $h$ link triangles are connected across $j\ge h-1$ edges, giving boundary length
\begin{equation}\label{eq:linklength}
 3h-2j
 \begin{cases}
 =h+2 & \text{if }j=h-1,\\
 \le h\le 5 & \text{if }j\ge h.
 \end{cases}
\end{equation}
For $j=h-1$ successive attachments along single edges give a disk. For $j\ge h$ the boundary has at most five edges, too few for two cycles. Thus the exposed squares form closed surfaces. As in Appendix~\secref{app:chains}, separate cancellation pairs the remaining pages across sides, giving coverings with one label per connected component.

Each lifted corner at an exterior vertex gives a visit. The incident squares trace a closed trail in the exterior link, one edge per square. No edge repeats, since the radial edge and an opposite square determine the page. Thus a trail of length at most five is a simple cycle.

A visit tracing a simple cycle of length $s$ uses $1+2s$ distinct vertices by the common-face axiom, counting the center, its neighbors and the opposite corners. Visits at distinct physical centers share no base vertex by Lemma~\ref{lem:pages}. Visits with the same physical center trace edge-disjoint trails and have distinct centers in the gluing by page uniqueness. Their stars in one piece can meet only at a common neighbor, since a diagonal pair determines a square and cannot be an edge. Such a neighbor, like a repeated direction along a trail, gives two lifts of one physical edge direction at a vertex.

\begin{lemma}\label{lem:liftchain}
A chain joining distinct lifts of one edge direction through a common vertex contains at least four cubes. With four cubes its link triangles are, up to relabeling,
\begin{equation}\label{eq:liftchain}
 xab,\quad abc,\quad bcd,\quad cdx.
\end{equation}
These cubes have no other join. The conclusion holds also for squares shared by more than two cubes.
\end{lemma}
\begin{proof}
Distinct lifts of $x$ have disjoint neighboring directions, since two incident edges determine their square. A shortest chain thus starts and ends with $xab,xcd$ for distinct $a,b,c,d$. Its intermediate triangles avoid $x$ and must cover the disjoint edges $ab,cd$, requiring at least two triangles. If just two, they share an edge, giving Eq.~\eqref{eq:liftchain}. Every join among the cubes gives a shared link edge at their common vertex.
\end{proof}

Lemma~\ref{lem:liftchain} excludes repeated directions in pieces of at most three cubes, cyclic pieces of four cubes and straight chains. Each visit therefore traces a simple cycle and simultaneous visits have disjoint stars in the gluing.

A tree of joins has spherical boundary. The cubes at a corner form a subtree of size $h$, giving length $h+2$ by Eq.~\eqref{eq:linklength}. Simultaneous visits occupy disjoint subtrees. In a shared cube their distinct centers would have intersecting closed edge neighborhoods unless antipodal, since every edge lies on the boundary. At antipodes any exposed square through either center meets the other neighborhood, and hiding all six squares requires six more cubes.

For subtrees of sizes $h_1,h_2$ adjacent across a square $f$, the centers are distinct and lie off $f$. Each uses its projection onto $f$ and both neighbors there unless a lateral join through the center removes a neighbor. At most $h_i-1$ such losses are possible, so disjointness requires
\begin{equation}\label{eq:adjacent}
 \bigl(3-(h_1-1)\bigr)+\bigl(3-(h_2-1)\bigr)\le4,
 \qquad h_1+h_2\ge4.
\end{equation}

Trees on four and five cubes thus admit at most two and three visits, respectively. One more would leave at most one extra cube, excluding adjacent occupied subtrees. All visits would then be leaves attached to the unused cube. Their stars are pairwise disjoint by the three-cube case applied to each pair and its common neighbor, requiring at least $3\cdot3>8$ vertices there.

\subsection{The obstruction to propagation}

Appendix~\secref{app:chains} treats the partitions into pairs and singletons as well as the straight four-cube chain with two singletons. Setting aside $3+1+1+1$, we show that each exterior vertex admits at most four visits in all remaining cases. Indeed, gluing $\ell$ cubes along a spanning tree gives $4\ell+4$ vertices. Closing a cycle removes at least two, since previously identified corners lie on both joining faces of each intermediate cube. A cyclic four-cube piece thus has at most $18$ vertices and a three-cube piece at most $16$, allowing at most two visits in either case. Two visits in a three-cube piece must both be triangular, since a cyclic piece has at most $14$ vertices and in a tree Eq.~\eqref{eq:adjacent} forces two nonadjacent singletons. Each pair or singleton admits at most one visit.

By Lemma~\ref{lem:visits} it therefore suffices to exclude switches. A five- or four-cube tree in a switch supplies three or two visits, respectively, leaving at most three cubes per occupied subtree. Hence every visit traces a simple cycle. These cycles share edges pairwise by the lemma, forcing distinct physical centers and disjoint stars. When one or two cycles are quadrangles and the rest are triangles, the switch persists along both directions of the splitting diagonal. Indeed, disjointness keeps the four centers distinct after either step, and each direction carries a square with three distinct labels.

\subsection{A tree of five or four cubes}

In $5+1$ the three visits to the tree trace cycles of lengths $s_1,s_2,s_3$. Disjointness gives
\begin{equation}\label{eq:treestars}
 3+2(s_1+s_2+s_3)\le 4\cdot5+4=24,
 \qquad s_1+s_2+s_3\le10 .
\end{equation}
Since $s_i\ge3$ and four triangles cannot form a switch, the lengths are $4,3,3$. By Eqs.~\eqref{eq:linklength} and~\eqref{eq:adjacent}, the subtrees have sizes $2,1,1$ and are pairwise nonadjacent. They form three arms attached to the unused central cube. Each short arm uses three vertices of its attaching square, while the long arm uses at least two.

Each short arm has at most two choices for its omitted vertex. If the short-arm squares meet, both omissions lie on their common edge. If opposite, each omits a vertex of the long-arm square to leave two free there. Since the central cube stays unoccupied, both splitting directions keep each short arm on its terminal square. Its corner and two neighbors give three distinct omissions, a contradiction.

Since $4+2$ allows only three visits, consider $4+1+1$ with a bent tree. Here both endpoints of the edge where two joining faces meet belong to at least three cubes. A visit tracing a simple cycle through four cubes leaves no second tree visit, and two triangles cannot sum to a simple six-cycle. A corner through three cubes has length five, so neither one nor two triangles can balance it. A visit from the remaining cube forces the three-cube subtree to lose both lateral neighbors across the attaching square.

Both losses are possible only if the last cube attaches to the middle cube of the bend. The attaching face must be perpendicular to the bend edge at its far endpoint. All four cubes contain that endpoint. Since each connected cover projects onto the entire sphere, the trail there must repeat a direction. Lemma~\ref{lem:liftchain} therefore gives a chain with coordinate triples
\begin{equation}\label{eq:bend}
 (x,a,b),\quad (a,b,c),\quad (b,c,d),\quad (c,d,y),
\end{equation}
where $x,y$ project to the same direction. A subset denotes the vertex with precisely those coordinates set to one. In a switch the two cycles from the tree have lengths $(4,4)$ or $(4,3)$. For $(5,3)$ the common cycle would be a triangle, whereas the symmetric difference of a pentagon and a triangle has even length.

For $(4,4)$ the first and last pairs each use just an edge of the middle square $(b,c)$, losing one lateral neighbor each. The lost faces meet the square along $b,c$, respectively, so the remaining edges are parallel to $c,b$ and intersect.

For $(4,3)$ the subtrees are nonadjacent. Up to reversal, the quadrangle occupies the first join and the triangle the fourth cube. Outside the third cube the quadrangle center is $a$ or $ab$. The star at $a$ contains the common vertex and $c$, leaving fewer than seven vertices of the fourth cube for the triangle. This also rules out a step from $ab$ to $a$. Of the other neighbors, $b$ lies in three cubes, and stepping to $abc$ gives a triangle in the second cube, adjacent to the only possible quadrangle on the last join. Only $abx$ remains, but the switch requires two directions.

\subsection{Four cubes with a cycle of joins}

Only $4+1+1$ can give a switch, and the four cubes have four joins. First suppose a leaf attaches to a triangle of joins. Since the third join contains the intersection of the first two, the triangle either forms a belt with opposite joining faces or surrounds a common edge. In the belt case there are $12$ vertices and all corners are quadrangular, regardless of twist. The leaf gives $16$ vertices and a pentagonal corner, which two triangles cannot balance and whose star leaves only $16-11<7$ vertices for another visit.

If the triangle surrounds a common edge, the three cubes form an interval times a disk of squares $(o,p_i,q_i,p_{i+1})$, indexed modulo three in cyclic order. Before the leaf is attached, the three cubes have $14$ vertices. The attaching square, like every exposed square of this piece, has a quadrangular corner at some $p_i$. Attaching the leaf gives $18$ vertices and makes this corner pentagonal. Its star loses at most the opposite corner of the attaching square, leaving at least $9-1=8$ old vertices in the star. Only a triangle fits beside it, since $18-11=7$. An unchanged triangle needs seven more old vertices, and a new one needs three vertices of the attaching square where the star already uses three.

Now suppose the joins form a four-cycle. If there is no common vertex, closure identifies four vertex pairs, leaving $16$ vertices. A bend again gives a pentagonal corner, which rules out a switch as in the belt case. Without a bend all corners are quadrangular and $2\cdot9>16$ excludes two visits.

If all four cubes share a vertex, every join contains it. The two intermediate cubes between opposite cubes then give two edges in their intersection. These coincide since opposite cubes share no square, giving a common edge. The piece is again an interval times a disk, now with indices modulo four. Only the $q_i$ give triangles. The star of $o$ fills its level. The star of $p_i$ uses $o,p_{i-1},p_i,p_{i+1},q_{i-1},q_i$ there and $p_i,q_{i-1},q_i$ on the other level. A $q_j$ star uses $p_j,p_{j+1}$ on both. Thus no quadrangle coexists with a triangle, nor $o$ with any $p_i$.

A switch would therefore require two quadrangles split by the singleton triangles. The diagonal represents the exterior square shared by the two singleton triangles, around which the switch persists. The two square directions are opposite in each quadrangle. At $p_i$ the opposite pair $q_{i-1},q_i$ would reach triangles, forcing steps toward $o$ and the other level's $p_i$. At $o$ the steps lead to $p_i,p_{i+2}$ for some $i$. Following either visit around the square therefore passes through a center. Starting at that center and using subscripts for levels, we obtain, up to symmetry,
\begin{equation}\label{eq:centerwalk}
 o_0,\quad (p_i)_0,\quad (p_i)_1,\quad o_1,\quad (p_{i+2})_1.
\end{equation}
Both endpoints project to one exterior vertex, contradicting the exclusion of simultaneous visits at $o$ and $p_{i+2}$.

\subsection{Three cubes with their remaining partners}

For $3+3$, all four visits would be triangular, ruling out a switch. For $3+2+1$, a switch requires a quadrangle from the pair, two triangles from the three-cube piece and the singleton triangle. Both splitting directions must preserve the two visits to the three-cube piece. A belt has only $12<2\cdot7$ vertices, too few for two visits.

Around a common edge and in a bent path the piece is an interval times a disk of squares $(o,p_i,q_i,p_{i+1})$, $0\le i\le2$. Each $q_i$ star contains $o$ on its level and $p_i,p_{i+1}$ on both. Around a common edge, $p_3=p_0$, so any two such stars intersect. The star of $o$ fills its level, leaving only the two centers on opposite levels as a possible pair. Every boundary step from either leads to a quadrangular corner $p_i$. In a bent path, $p_3\ne p_0$ and the other triangular corners $p_0,p_3$ use $o$ on both levels. Only $q_0,q_2$ on opposite levels can occur together, and only the interval step could preserve this pair.

In a straight chain the visits must lie at opposite ends by Appendix~\secref{app:chains}. Both splitting directions run along the terminal squares. If the ends carried the two unrepeated labels, they would trace the same triangle and the same axial step would take both into the interior. Hence one end and the singleton share the common triangle. Its two edges off the diagonal each carry three distinct labels. The axial step preserves these labels but excludes a second chain visit. Lemma~\ref{lem:visits} then requires the three cycles to coincide, yet the interior visit gives a quadrangle and the singleton a triangle.

For $3+1+1+1$, sum the labels of identical singleton shells over $\F$ and omit zero sums. At each exterior vertex the remaining singleton triangles are distinct by Appendix~\secref{app:chains}. Each remaining triangle has an edge in no other singleton triangle, since at most two others meet it in at most one edge each. Its group label is therefore a sum of three-cube visit labels. With at most one such visit all nonzero labels agree.

If two such visits occur, each has a step to a corner admitting no second visit. Step inward in a straight chain, from $q_0$ or $q_2$ to an adjacent $p_i$ in a bent path, or from $o$ to $p_i$ around a common edge. At the new corner both squares along the step must therefore have singleton partners carrying the visit's label. The same shells cover those squares with unchanged labels at the original corner.

Equal visit labels force all nonzero labels to agree. Otherwise both occur among the singleton groups. A third label leaves just one group per visit to cover its two squares. These determine the triangle, so each visit cancels its matching group, leaving the third unbalanced. With at most two distinct nonzero labels per row, only equalities remain.

Side rows cancel by the pairings. In this last case opposite rows depend on singleton shells only through group sums, so we tabulate their weights locally for each sum, including forced zeros. The other cases use Lemma~\ref{lem:visits} or Appendix~\secref{app:chains}. Restoring affine offsets and convolving parities on $H$ as in Lemma~\ref{lem:pages} completes the evaluation.
\section{Contacts along edges and vertices}\label{app:contacts}

As in Appendix~\secref{app:separate}, the six measured cubes have at most four joins and no square belongs to three cubes. When side equations couple distinct lifts of an edge, we distinguish two cases according to the homology of the marked lifts.

\subsection{Marked edges and the nerve}

In the separated union, formed by gluing only along common squares, call a preimage of an edge a lift and a preimage of a vertex a sector. Cubes in a sector are connected by joins through the vertex. Mark an edge lift if its homogeneous page labels sum to a nonzero value at some side square over its edge, counting missing pages as zero. This sum agrees at both endpoints. At each radial edge the sums within a sector add to zero, since each incident exposed square contributes twice. Thus a mark is never alone on its physical edge or in an incident sector.

\begin{lemma}\label{lem:marks}
For six measured cubes, each marked physical edge has exactly two marked lifts, and each sector meeting a mark has two marked incidences. This holds also for multiple joins when each lift contributes all its exposed squares.
\end{lemma}

\begin{proof}
Fix an endpoint $u$ of a marked edge. In its link, cubes give triangles of directions and shared sides give joins. For each marked direction $x=uv$, choose a cube through $v$ avoiding $u$. If none existed, every sector at $v$ would have one lift of $x$, and every other direction would have a unique lift determined by its square with $x$, so the mark on $x$ could not continue at $v$. In the graph $J$ on marked directions at $u$, join two directions if they share a triangle. Their far endpoints are opposite corners of a square through $u$, so no cube avoiding $u$ contains both. The cubes chosen at the far endpoints thus give a proper coloring of $J$, leaving at most $6-\chi(J)\le5$ triangles in the link.

Suppose two marked lifts of $x$ lie in one sector. To leave each lift, a chain must cross a side opposite $x$. These sides are pairwise disjoint for distinct lifts, so the triangles across them are distinct and avoid $x$. Three lifts would therefore require six triangles. For two lifts, a shortest chain has four or five triangles by Lemma~\ref{lem:liftchain}. If another marked direction $y$ shares a triangle with $x$, the coloring bound leaves just the four triangles of Eq.~\eqref{eq:liftchain}, in which only $x$ has distinct lifts. Otherwise a four-triangle chain omits $y$ entirely, leaving at most one triangle for it. In a five-triangle chain $y$ can occur only in the middle three triangles, too short a chain to connect distinct lifts by Lemma~\ref{lem:liftchain}. Thus $x$ is the only marked direction at $u$.

Three marks in one sector would now give three distinct directions, each repeated outside. They cannot be independent in $J$, since this would require six triangles. Nor can they form a clique, since at most three triangles would then be available. Indeed, either inside or outside the sector a single triangle would have to contain all three directions. Each triangle on the other side could contain at most one, since sharing two forces a join.

Since $J$ has an edge, at most four triangles remain available. No triangle contains all three directions, so there must be two triangles inside and two outside. The two joined triangles inside carry one common marked direction and both noncommon directions. No outside triangle can contain the common direction with either of the other two without joining the sector. Hence the other two occur together outside, completing a clique.

Finally, three marked lifts of $uv$ require at least three cubes on $uv$ and an extra cube at each endpoint. Some endpoint $u$ has just one extra cube $R$. Connecting two lifts needs two intermediate triangles avoiding $uv$, so the lifts occupy distinct sectors. Each continuing direction must occur in $R$, since cubes sharing it and $uv$ share a square. If $R$ joins one such sector, two directions belong to it. The other sectors cannot both use the remaining direction without sharing a side through $uv$. If $R$ joins none of the sectors, it alone has three marked directions, also impossible.
\end{proof}

The marks form disjoint closed curves in the separated union. Suppose their nonempty sum bounds a binary $2$-chain there. The image of this chain in the physical union is a cycle because marked lifts cancel in pairs by Lemma~\ref{lem:marks}. Any filling would lift to a $3$-chain with the original $2$-chain as boundary, since every square and cube lifts uniquely. This contradicts the chain's nonzero boundary. Thus the physical union has nonzero $H_2$ over $\F$.

\begin{lemma}\label{lem:smallnerve}
If the union of six cubes has nonzero $H_2$ over $\F$, their nerve is either the boundary of an octahedron with possibly some additional edges between opposite vertices, or a triangulation of the projective plane in which every vertex link is a five-cycle.
\end{lemma}

\begin{proof}
All nonempty intersections are faces, hence contractible. The nerve lemma~\cite{Barmak2011} applied to barycentric subdivisions gives the homotopy equivalence. Every vertex link of the nerve is flag, since pairwise intersecting faces of one cube have a common point by their coordinate descriptions.

In a nonzero homology representative of minimum support, each occupied vertex has an even link graph on at most five vertices. A triangle would give three tetrahedral faces by flagness, so adding the tetrahedron boundary would reduce support. Each link is therefore a four- or five-cycle, as a triangle-free graph on five vertices cannot contain two edge-disjoint cycles.

Let $f_i$ count $i$-faces of the support and $n_5$ count its degree-five vertices. Counting incidences gives
\begin{equation}\label{eq:nervedegrees}
 3f_2=2f_1=4f_0+n_5\equiv0\pmod 6 .
\end{equation}
Here $f_0\ge5$, and $f_0=5$ would give $2f_1=20$ in Eq.~\eqref{eq:nervedegrees}. Thus $f_0=6$ and $n_5\in\{0,6\}$, giving
\begin{equation}\label{eq:nervefaces}
 (f_0,f_1,f_2)=(6,12,8)\quad\text{or}\quad(6,15,10).
\end{equation}

A chord $ac$ across consecutive vertices $a,b,c$ of the support link at $v$ gives a tetrahedron $vabc$ by flagness of the full link. Only $vab,vbc$ occur by minimality. Adding the boundary replaces them by $vac,abc$, changing the incident triangle counts at $(v,b,a,c)$ by $(-1,-1,1,1)$. This contradicts Eq.~\eqref{eq:nervedegrees}, since both representatives have minimum support and hence uniform degrees.

In degree four the graph is $K_6$ minus a perfect matching, with all eight octahedral triangles. In degree five the connected closed surface has Euler characteristic $6-15+10=1$, hence is a projective plane~\cite{Gallier2013}. Any extra triangle gives a link chord in either case, and neither admits a tetrahedron.
\end{proof}

When the marks bound in the separated union, Lemma~\ref{lem:smallnerve} leaves two possible nerves. By Lemma~\ref{lem:pages}, the groups at an exterior vertex have disjoint sets of base vertices, each of size $1+q+\ell\ge7$ for $q$ link directions and $\ell$ link edges. With two groups the opposite rows match their projected links and labels edge by edge. In either nerve a side row has at most four remaining entries. A branch is a row with a nonempty relation after cancelling equal labels. Its three or four distinct labels persist at the other endpoint.

\subsection{The projective plane}

In the projective plane each edge belongs to two triangles. Thus each pair of cubes meets in a face containing two disjoint triple contacts, so their intersection is an edge or a square. In each cube the five contacts form an induced five-cycle under intersection. At least one is a square, since the cube graph is bipartite. Two meeting squares force a third join, since the two neighboring cubes share the intersection edge and another disjoint triple contact. The remaining cubes each need a join, giving at least $3+\lceil3/2\rceil=5>4$ joins. Two disjoint contact squares would be opposite, forcing two consecutive edges of the five-cycle perpendicular to both squares, which is impossible. Thus the joins form a perfect matching.

All triple contacts are points. By Eq.~\eqref{eq:nervefaces}, inclusion-exclusion gives the vertex count
\begin{equation}\label{eq:projectivecount}
 48-(3\cdot4+12\cdot2)+10=22<9+7+7.
\end{equation}
A nontriangular group needs nine vertices or more, so three groups must all be triangular. A branch requires two matching groups of at most eleven vertices each. Their simple links have minimum degree two and maximum degree at least three, so
\begin{equation}\label{eq:branchsize}
 q\ge4,\qquad 1+q+\ell\le11,\qquad 2\ell\ge2q+1 .
\end{equation}
These inequalities force $q=4$ and $\ell\in\{5,6\}$.

At a triple without a join the link consists of a central triangle with a triangle attached along each side. With a join it is a quadrangle with a triangle on two opposite vertices. Other sectors give only triangles or quadrangles. This excludes $K_4$, leaving two matching diamonds. The outer paths have constant labels, so both trivalent directions carry the same three distinct labels and propagate the diamonds.

A cube is doubled at a trivalent direction if it supplies two pages there. In a cube $A$ with mate $B$ the four other contacts form a path $u_0,\ldots,u_4$ from $A\cap B$ back to it. Its end edges are perpendicular to this square and its middle edges lie on the opposite face. At an interior vertex of this path, doubling $A$ along one path edge forces its whole triangle, since its third direction has degree two. Thus the other path edge also doubles $A$, even if the two other cubes are joined. At an endpoint, doubling a joined cube forces the whole joined quadrangle and its diagonal. The trivalent directions double the respective joined cubes. Thus every branch reaches all three interior vertices of a doubled cube $A$.

The group at $u_2$ uses every vertex of $A$ except the antipode of $u_2$, which lies off all four contact edges. A whole triangle in the matching diamond would make the corners overlap on the pair contact. It therefore uses a joined quadrangle of cubes $C,D$, covering three vertices on the join and three on each opposite face. Hence $A\cap C\cap D\ne\varnothing$, since otherwise $A\cap C$ lies on the opposite face of $C$ and meets the base vertices of the matching group.

Following the trivalent directions to $u_1,u_3$ gives matching whole triangles in $C,D$, respectively. Disjointness forces $A\cap C,A\cap D$ to contain the respective antipodes $u_4,u_0$. These contacts are the disjoint end edges, contradicting the triple intersection. Thus no branch occurs. Two groups give equalities, and with three triangular groups the relation propagates by Lemma~\ref{lem:visits}.

\subsection{The octahedron}

Index the six cubes by faces of an abstract cube $K$. Its vertices represent triple contacts. Each edge represents a pair contact, necessarily an edge or square since it contains the two disjoint triples at its ends. Cubes indexed by opposite faces can meet only away from other contacts. If they share an edge, each cube's two incident faces have equal labels by continuation around the other two directions at one endpoint. If they share a square, the exposed faces pair along each edge. Neither type of contact gives a branch.

Two joins at a vertex of $K$ force the third as before. The triple contact is an edge at such a full vertex and a point elsewhere. At most four joins allow at most one full vertex. Only unjoined edges of $K$ can branch. For $j$ joins on $K$ and $h$ full vertices, inclusion-exclusion before opposite contacts gives
\begin{equation}\label{eq:octacount}
 48-\bigl(4j+2(12-j)\bigr)+\bigl(2h+(8-h)\bigr)=32-2j+h .
\end{equation}

At a triple point without joins, each cube gives a triangle connecting two contact directions by paths of lengths one and two. With one join, the unpaired cube gives such a triangle and the joined pair a quadrangle connecting the contact directions by two paths of length two. Labels are constant along paths, and the side equations equate the sums of the two path labels in each triangle or quadrangle. A zero sum gives equalities. Otherwise all contact directions occur. A branch requires both paths in some triangle or quadrangle and, at a one-join point, persists with identical labels on the other direction.

\paragraph{No full vertex.}
The joins on $K$ form a matching. Distinguish the eight triple points. In a cube with no joins on $K$ they form a square. With one join they still do, since two perpendicular contacts leave the joining square and the fourth contact links their far endpoints. With two joins the joining squares are opposite and connected by perpendicular contact edges. Their distinguished points may then be diagonally opposite.

Every group uses at least three distinguished vertices. A whole triangle misses one cube vertex. A joined quadrangle uses three vertices on the joining square and three on each opposite face, each containing two distinguished points. An extra join between opposite members lies opposite both distinguished squares, so its quadrangle uses at least six distinguished points. At a triple with nonzero path sum the center and contact neighbors suffice. Thus at most $\lfloor8/3\rfloor=2$ groups occur.

A branch at a triple without joins uses at least five distinguished vertices, counting the center, its three neighbors and another vertex from the direct edge of a whole triangle. Its partner can use only three, requiring a one-join point without the direct edge of the unpaired triangle. Three paths of length two cannot match a link containing a triangle. Thus both branches occur at one-join points.

If both quadrangle paths occur, the distinguished corners of the joining square must be diagonal. Otherwise the path through the other distinguished corner covers both adjacent distinguished squares, using six vertices and leaving only two. Both joined cubes therefore have two joins each. Following either contact edge reaches a parallel join across the intervening cube, preserving both paths and the unpaired cube. Iteration around its distinguished square forces four parallel joins.

Otherwise a whole unpaired triangle and one quadrangle path form a diamond. Either trivalent step preserves both incident faces of the unpaired cube. A join there involving this cube would give both quadrangle paths, forcing opposite joins in a cube unpaired at one corner. The cube stays unpaired, again forcing four parallel joins.

\paragraph{Four parallel joins.}
The four joining squares are transverse squares of a cyclic belt of four cubes. Each has one distinguished corner on each remaining cube, or cap. Transport across successive belt cubes preserves the cap corners but may permute the other two after one circuit. With both quadrangle paths present the distinguished corners are diagonal. The group uses both nondistinguished corners on three consecutive transverse squares. Its partner needs a belt path using a nondistinguished corner on each of three consecutive squares, contradicting disjointness.

Thus two diamonds match. Each uses all four distinguished vertices of its cap and at least three vertices of the opposite, terminal square, forcing distinct caps. The shared edge of each diamond's triangles is the direct cap page. Following its four sides returns to the same radial edge. The belt path uses a nondistinguished corner, since the matching diamond occupies the other cap. Continuation fixes this third corner, making the return permutation the identity.

The direct cap pages match. Mismatched lateral paths would pair a terminal corner with a nondistinguished belt corner. The latter has a whole quadrangle, the former a triangle, possibly with a second edge-disjoint triangle at an opposite contact. These links cannot match. The terminal corners also cannot occupy one radial group, where their distinct link edges could not pair. Hence the cap laterals match throughout, and square uniqueness matches the terminal squares.

Write $b$ for the common direct label, $a$ for the lateral and terminal label and $c$ for the matched belt label. Then $a+b+c=0$. Flipping both caps preserves all rows, since cap pages have paired images and each boundary edge sees two flips per cap. These choices use disjoint pages, since a direct page determines the laterals via the diamonds and hence the terminal page. For fixed $c$, summing over $(a,b)\in\{(0,c),(1,1+c)\}$ as in Eq.~\eqref{eq:unary} leaves a unary weight on $c$ and only binary belt equations.

\paragraph{One full vertex.}
Distinguish an endpoint of the full triple edge so the distinguished points in each cube form a square. In a cube with joining squares $x=0$ and $y=0$, the other two contacts on $x=1$ and $y=1$ meet at a common third coordinate specifying this endpoint. Across each join the nonfull triple point is adjacent to just one such endpoint, so the choices agree. Each remaining cube has at most one join. All cubes are prisms over their distinguished squares. Opposite contacts are at most points since one member of each pair has two adjacent joins.

Only the triangle of terminal squares at the other endpoint can use fewer than three distinguished vertices. The previous counts apply at ordinary triples. A terminal corner of a join forces the quadrangle containing both laterals on unjoined edges, and the distinguished endpoint sees all three distinguished squares. By Eq.~\eqref{eq:octacount}, $j\ge3$ and $h=1$ give at most $33-2j\le27<4\cdot7$ vertices. Three groups thus require the exceptional triangle.

Each square of this triangle has a corner over a nonfull neighbor of the full vertex. The quadrangle forced there and the exceptional triangle would share a base vertex, excluding the triangle at this image. Hence at most two groups occur there, making every opposite row binary.

Each branch has a matching branch over the same projected direction. Indeed, a third, exceptional group contributes zero or two edges with identical labels. These cannot both pair with distinct branch labels. If neither pairs with the branch, the other group needs at least $3+2=5$ edges there. Thus when present they pair one with each group, leaving identical sets of branch labels.

Each branch uses at least four distinguished vertices. Two quadrangle paths use six, a whole unpaired triangle covers its distinguished square, and a triple without joins needs five. Both branches must use whole unpaired triangles at one-join points. Transport forces four parallel joins, incompatible with a full vertex. Thus only equalities remain.

\subsection{Marks that do not bound}

Suppose the marks do not bound in the separated union. Each loop there is homologous to a walk in the join graph. Split it into paths in cubes, insert joins at lower-dimensional contacts and move crossings to square centers by contractibility. A join cycle whose squares share a point is null-homotopic. Since two simple cycles require at least five edges, nonbounding marks force a unique simple join cycle, of length three or four, generating first homology. Call its union the belt. A belt cube is straight if its joining squares are opposite and bent otherwise.

\paragraph{Three joins around the belt.}
Every member is straight, as a bend forces a triple intersection. The three disjoint transverse squares cover the belt vertices, and each pair of levels lies in a common cube. Hence an outside cube without a join to the belt meets it in at most an edge, since intersection vertices are pairwise adjacent. A joining square spans two levels and exhausts the contact, as a vertex on the third would force two further joins.

An isolated outside cube has at most one marked edge with the belt and one with each other outside cube, too few for a cycle. The one possible extra join attaches a cube without extra contact or forms a separate pair supplying at most two belt edges. Neither permits a nonbounding curve.

\paragraph{Four joins around the belt.}
Opposite cubes cannot both bend. Their hinges, where joining squares meet, would lie in the other opposite pair's intersection, hence coincide and meet all four joins. Across a bend the opposite cubes meet exactly along its hinge. Across two straight cubes any contact would have to avoid both, forcing both contacting cubes to bend. Thus each belt edge has only one lift within the belt.

For each marked edge of an outside cube $R$ or $T$ shared with the belt, choose a belt cube containing it as carrier. Distinct edges on one cube have distinct carriers, since all joins are used. With four carriers and at most one edge shared by $R,T$, any nonempty marks on either form a square.

If the common edge $xy$ is marked in both, each square contributes a three-edge belt path from $x$ to $y$. To see that their combined winding vanishes, read both carrier lists from $x$ to $y$. A transition between opposite carriers passes through the unique intervening bend. This cube is absent from the list, since it cannot meet the outside cube in an edge and a transition point off that edge. Likewise a carrier at either endpoint cannot occur elsewhere on either list.

Different first carriers are absent from each other's lists, forcing a common last carrier and lists $A,B,C$ and $D,B,C$. Since neither $B$ nor $C$ contains $x$, $A,D$ are adjacent. Exactly one, say $A$, is opposite $B$, so its transition goes through $D$. Including the change at $x$, the unoriented edges sum over $\F$ to
\begin{equation}\label{eq:beltsum}
 (AD+DB+BC)+(DB+BC)+AD=0.
\end{equation}
Reversing the paths treats different last carriers. If the two lists have the same first carrier and the same last carrier, write them as $A,B,C$ and $A,D,C$. For adjacent $A,C$, expanding transitions through missing carriers gives identical routes. Otherwise one of $A,C$, say $A$, is straight. Thus $x$ lies in its joining square with $B$ or $D$. The first edge of the path using this join has both endpoints there, placing two successive edges in the second carrier, a contradiction.

A square carried entirely on the belt uses all four carriers cyclically, leaving none for a transition across a bend. Each carrier is straight, since in a bent cube an edge connecting the joining squares lies in one of them, putting consecutive edges in one carrier. Each square winds once, so two cancel over $\F$. Only one marked square of $R$ following a longitudinal ring of a straight belt remains.

A whole belt corner uses three vertices on each of three consecutive four-vertex levels. A partial corner occurs only on the marked ring and uses at least two per level, including the ring vertex, since each path between longitudinal directions crosses a transverse direction. Two partial corners meet on the ring, and $3+2>4$ excludes a whole corner with any other. Thus only one group can use the belt, even with a twist.

A group using both $R$ and the belt covers at least three ring vertices for nonzero path sum. For zero sum, $R$ supplies a whole triangle, also covering at least three. This excludes a separate group of $R$. The only possible branch partner, a triangle of $T$, cannot match a branch. Thus at most three groups occur, one using the belt and the others using $R,T$ separately. With three, each is a whole corner with one label. Lemma~\ref{lem:visits} applies to triples of distinct labels. All other rows reduce to equalities. In each case we restore the affine offsets and combine weights by parities on $H$ as in Lemma~\ref{lem:pages}.
\section{Forests with a square shared by at least three cubes}\label{app:stars}

A square is \emph{multiple} if at least three of the six measured cubes contain it. Several independent labels can meet along its perimeter. When the incidence graph of cubes and shared squares is a forest, we first separate the side equations and then evaluate the sum for components with one or two multiple squares.

\subsection{Separating the contacts}

Let $X_F\subseteq X$ be the union of the measured cubes. Gluing their copies only along shared squares and their subfaces gives the separated union $Y$, with a unique lift of each square of $X_F$.

\begin{lemma}\label{lem:starcontacts}
Suppose a multiple square is present and at least one lift is marked. The sum of all marked lifts is a nonbounding binary $1$-cycle in $Y$ with zero image in $X_F$, even when the incidence graph contains a cycle.
\end{lemma}

\begin{proof}
Count all exposed squares, including multiple squares in $S$. Lemma~\ref{lem:marks} gives a cycle mapping to zero. If it bounded, the lifting argument following that lemma would give $H_2(X_F;\F)\ne0$. By Lemma~\ref{lem:smallnerve}, each nerve link would be a four- or five-cycle, possibly with an isolated vertex. Yet two neighbors meeting a cube in the same square are adjacent in its link with identical adjacencies to all remaining vertices.
\end{proof}

For a component of $Y$ on $s$ cubes, count the incidence tree edges and the four vertices added by each attachment along a square. This gives
\begin{equation}\label{eq:forestcount}
 \sum_{f\ \mathrm{shared}}(r_f-1)=s-1,\qquad
 8+4(s-1)=4s+4\ \text{vertices}.
\end{equation}
Here $r_f$ is as in Eq.~\eqref{eq:seedboundary}. The attachments preserve contractibility, so Lemma~\ref{lem:starcontacts} excludes marks. The homogeneous side equations hold on each lift.

Here and in Appendix~\secref{app:cyclic}, before we reduce side equations to identifications, a visit consists of the remaining pages at one exterior vertex with a common lifted center in $Y$. Its rank is the dimension of the span of its labels over $\F$. Rank one gives a single label as in Section~\secref{sec:six}. In a forest we show that simultaneous visits share no base vertex in $Y$.

At an exterior vertex $z$, suppose a visit at $u$ uses two directions with the same physical image. A shortest chain through $u$ connecting them needs at least four cubes by Lemma~\ref{lem:liftchain}. First consider a component with one multiple square $R$. For $u\notin R$, the boundary link through $h$ cubes is a cycle of length $h+2$, since each attachment replaces one edge by two. For $u\in R$, each side with $h_i$ incident cubes contributes a path of length $h_i+1$ between the two directions of $R$. The square $R$ may contribute a direct edge, the cap. The separated equations force whole cycles or paths, with at least two paths at $R$ counting the cap.

The visit connects the repeated directions through $h\ge4$ cubes and uses at least $h+2$ link edges. Its base squares contain $u$ and its neighbors in each cube, meeting every face. Each opposite partner has a center distinct from the image of $u$ and avoids the images of these vertices. Each remaining cube supplies at most three faces, since faces at distinct centers are disjoint. Equality requires a corner triangle on seven vertices. Hence
\begin{equation}\label{eq:repeated}
 h+2\le3(6-h),\qquad h\ge4 .
\end{equation}
Thus $h=4$ and both remaining cubes supply triangles.

The four cubes form a shortest chain. For $u\in R$ at most two lie on $R$, leaving an unused cube there with three vertices already occupied. For $u\notin R$ at most one lies on $R$. Both triangles then use at least three vertices of $R$ each, forcing a common physical center on $R$ and requiring its unique page twice. A component without a multiple square has at most three cubes.

With two multiple squares, orient the forest away from the chain. Each multiple square requires at least one extra cube on a chain join or two off the chain. Hence the four-cube chain has two triple joins, each with one extra cube. Write its end triangles as $pab,qcd$ with repeated directions $p,q$, absent from the middle and extra cubes by minimality. The images of $a,b,c,d$ are distinct since another coincidence gives a common square. The middle triangles contain $a,b$ and $c,d$ respectively and share two directions, so use only $a,b,c,d$.

The separated equations force all four edges incident to $p$ or $q$. The visit uses the center and its neighbors in each chain cube and three vertices of each extra joining square. Only the two opposite faces remain to match four edges.

Thus each visit uses directions with distinct images. Uniqueness of the physical side square makes transport along lifted edges reversible. For distinct lifts of one physical center, a shared base vertex cannot be a center or a diagonal neighbor, since a diagonal pair determines a unique square and lift. A shared immediate neighbor would, by transport, have two directions with the same image in one visit. This proves disjointness. Adding the separated rows recovers the physical rows, so all reductions use the kernel of Lemma~\ref{lem:pages} with the original offsets, weights and base equations.

\subsection{Stars and their short extensions}

The multiple square $R$ is the root of a star. Its incident cubes start the arms. Directions along the perimeter are angular, those into the arms axial. With one multiple square, each arm has a private boundary disk. Starting with the five faces other than $R$, each attachment replaces one boundary square by five. Interior edges give unique continuation with equal labels, even around perimeter vertices since their links are paths. The pages thus cover the disk, and each connected covering is a copy by simple connectivity. The opposite faces project each copy to the exterior with four distinct perimeter vertices, since each position uses at least three vertices of $R$.

On a fixed kernel vector, let $b_i,c$ be the bits of arm $i$ and the cap at a projected ring, using zero for an absent arm or cap. All four perimeter rows give
\begin{equation}\label{eq:caprule}
 \sum_i b_i=c\qquad\text{in }\F.
\end{equation}
For a joined pair $c=0$. When we sum over the bits satisfying Eq.~\eqref{eq:caprule}, we evaluate the weights with the original affine offsets.

A one-cube arm is short, with terminal square opposite $R$. A star of short arms is ordinary. Each corner uses at least three vertices of each level, so projected arms meet only along a common root ring, determined by transport of its two directions. A singleton projects to a complete shell. By Appendix~\secref{app:chains}, two incident faces determine it and identify a matching short arm if both are private to that arm.

Complete each short arm in the opposite equations by a formal root face with the arm label. By Eq.~\eqref{eq:caprule} their sum gives the actual cap contribution. Add the labels of identical singleton shells, assigning each matching sum to one matching arm and adding it to the arm label. At each projection, sum over the original arm and assigned singleton bits conditional on the resulting bits, imposing the original cap rule. Any nonzero total on a formal root face has an actual cap or singleton square. Active arms and unmatched singletons below refer to the resulting nonzero labels.

\begin{lemma}\label{lem:twostars}
The weighted sum in Lemma~\ref{lem:pages} is polynomial-time computable for one ordinary star with at most three singletons, or two ordinary stars with at most one singleton. The two-star assertion also applies when the two cap rules are imposed separately and some arms have already been removed.
\end{lemma}

\begin{proof}
For one star the completed arms and singletons give at most six distinct triangles at an exterior vertex, since arm axes differ and matching singletons have been assigned. The opposite equations and the cap rule give zero weighted boundary, so Lemma~\ref{lem:sixtriangles} equates the nonzero aggregate labels. At a terminal corner of an active arm the other arms are absent, since arms meet only at the root ring. Each unmatched singleton cancels at most one edge of the link triangle, so three are needed. At the common root ring all active arms carry the same label. The local sum thus depends on at most one bit. Identify these bits wherever nonzero groups meet, as in Appendix~\secref{app:chains}.

For two stars, a terminal must meet the other star. Of the two faces at each terminal or axial edge, the other star supplies at least one, since a singleton supplying both would have been assigned. Following these edges in both directions pairs whole projections disjointly. Every face of an unmatched singleton needs a star partner, so connectivity confines it to one pair. The pairs and local assignments have bounded size, as required by Lemma~\ref{lem:pages}.
\end{proof}

\begin{lemma}\label{lem:onearm}
Suppose a three-arm star has one arm extended by one cube, with either two singleton cubes or one joined pair outside the star. The weighted sum in Lemma~\ref{lem:pages} is polynomial-time computable.
\end{lemma}

\begin{proof}
Let $L,M,N$ be the successive levels of the extended arm, with $R=L$ if straight. For a bend use coordinates $y,z\in\{0,1\}$ on each level, with $R$ the lateral at $z=0$ between $L,M$. Each disk visit uses at least three vertices of $M$, except at $L,z=0$ in a bend, where it uses two of $M$ and three of $L$. Thus visits cannot overlap. At $M$ off $R$ the quadrangle uses at least two root vertices, excluding short arms.

A joined pair must match this quadrangle. The edge between consecutive matched middle corners is angular for the pair, since an axial step leads to a triangle. The opposite link direction is then angular too, aligning the slabs. Two adjacent laterals determine the terminal face by continuation to the terminal corner, then the remaining laterals. If $L=R$, the middle corners already determine all four laterals there. The pair supplies the missing root face.

Two singletons must split the quadrangle into triangles with the disk label and cancel their diagonal. They either give the two slabs as above or each take both faces through one angular direction. In a bend this latter split transports distinct triangles to $L,z=1$, where only the disk triangle can meet them.

In a straight arm this transverse split propagates around $M$, since the faces sharing an angular edge stay together at both ends. Index corresponding vertices $L_j,M_j,N_j$ modulo four. The singleton on $j,j+1$ contains both columns of $L,M,N$. Neighboring singletons share a face through $L_j,M_j,N_j$ with fourth vertex $W_j$, giving lateral faces between $L,W$ and $N,W$. All four shells are distinct, since adjacent shells split a quadrangle and opposite ones together use twelve vertices. The $W_j$ form a fourth disjoint ring. Coincidences at equal or neighboring indices violate shell injectivity, and opposite indices would require four singleton visits.

At $L$ both singletons are occupied. The two laterals toward $W$ force one short arm with the disk label, since arm axes differ. Thus the root sum vanishes. At $W$ the remaining triangle between $N,W$ includes the short terminal. Both singletons are occupied, and the terminal uses three root vertices. Only another extended disk's far terminal could match. Its axial step leads to a middle corner, impossible at neighboring $W$ vertices occupied by short terminals or at $N$ occupied by the original disk. This excludes the transverse split.

For the slab matching, the middle corners exclude any other disk, so the matching slabs belong to this disk alone. Their middle faces cancel, leaving the formal root face with the disk label. Sum the matching bits locally subject to the physical cap equation. Two singletons cannot support an unmatched short terminal. For a joined pair, Lemma~\ref{lem:twostars} handles any remaining pair and short arms.
\end{proof}

The remaining case with two three-cube components pairs a three-arm star with a straight or bent three-cube chain. By Appendix~\secref{app:separate}, simultaneous chain visits occupy different terminals. Each axial step reaches a join of link length at least four. If the root has rank at least two, both terminal triangles must occur with independent labels. Each cycle in the root paths uses two full paths, so the triangles share the cap and each uses one arm. Both labels persist around the cap, preventing an axial step along a cap edge. Along an arm axis the unique chain visit of length at least four would meet only a short terminal triangle. Thus the root has one label and at most three visits occur anywhere, as required by Lemma~\ref{lem:visits}.

\subsection{One multiple square in a tree of five or six cubes}

A visit off $R$ is regular, with one simple cycle and one label. At most one visit per exterior vertex lies on $R$. The $j$ paths used by this visit, counting the cap if present, share only their angular endpoints and have total length $h$. Their labels sum to zero. For six cubes we exclude rank greater than one. For five cubes and a singleton we reduce the rank to one by summing over the singleton bit.

\paragraph{A tree of six cubes.}
Suppose a projected root ring has rank at least two. At each corner the zero sum forces $j\ge3$, and only the cap can have length one, so $h\ge2j-1$. Counting the base vertices by their distance from the center gives
\begin{equation}\label{eq:rootfootprint}
 1+(2+h-j)+h=3+2h-j\ge3j+1\ge10.
\end{equation}
The rank assumption requires two regular partners, and $10+3\cdot7>28$ excludes a third. Their labels are independent, so their cycles cover the root paths and use no other edges. For $j\ge4$, both partners must be triangles since $13+7+9>28$, yet six edges cannot cover $h\ge7$. Thus $j=3$ and the cycles share one path.

If the shared path has length $\ell$, the cycles have total length $h+\ell$. Together with the $2h$ base vertices of the root visit in Eq.~\eqref{eq:rootfootprint}, this gives
\begin{equation}\label{eq:rootpaths}
 2h+2(h+\ell)+2\le28,\qquad 2h+\ell\le13.
\end{equation}
Without a cap, $h\ge6$ and $\ell\ge2$ contradict this bound. Thus two arms and the cap are active. Write $A,B$ for their first cubes. A shared cap gives $\ell=1$ and $5\le h\le6$. Otherwise $h\ge\ell+3$, so Eq.~\eqref{eq:rootpaths} gives $3\ell+6\le13$ and $(\ell,h)=(2,5)$. The common path carries the sum of the two distinct regular labels and persists around the ring by angular transport.

Each partner traces a simple four-cycle in $Y$, since successive angular directions differ and the label returns to its unique visit. Every such cycle bounds a square. An excursion through a leaf cube off its join needs at least three edges, so a one-edge return closes it in that cube. Now remove leaves inductively. The square is exposed if the partner uses the cap and internal otherwise, when the angular directions are nonadjacent in its link.

Assign $A,B$ to the root and assign each partner the cube on its exposed square or both on its internal square. Only a shared arm path permits an internal square. For each assigned cube a capped visit uses all four angular vertices and at least two opposite vertices, three for a length-two path, since at most one lateral attachment can lengthen it. An interior visit uses three vertices per level. Hence no cube is assigned twice. Over the four positions every axial neighbor occurs, covering each assigned cube's vertices. Thus regular assignments avoid $R$.

Cubes assigned to different visits cannot adjoin. Each visit uses at least two vertices per face, three for a capped path of length two. An interior partner has no lateral joins, since both paths always have length two, and uses three opposite vertices. On a capped cube's lateral join, a corner there uses both angular vertices and its axial neighbor. A common opposite face would thus require both paths lengthened at every position. Each cube needs lateral joins along two opposite edges. These four joins and the mutual join leave no room for a multiple square by Eq.~\eqref{eq:forestcount}.

An unassigned first cube $C$ can meet a regularly assigned cube along a square only opposite $R$. An interior partner would leave five assigned cubes, and this single terminal of $C$ cannot connect both regular groups. Both partners must therefore be capped, on cubes $D,E$. Connecting them requires another cube $G$, which cannot meet $R$ in a fourth arm since parity would remove the cap. Neither partner can attach to $A,B$, so at least one active arm, say $B$, is short.

Let $D$ match $B$. Its cap and four laterals occur, leaving only its opposite face $K$ as a join. Follow the laterals to the other ring. The terminal of $B$ uses three root vertices, excluding root visits. The visit on $K$ has length at least four, leaving room for one more visit since $9+3\cdot7>28$. The first two visits carry the same label, and their cycles share both edges through the incoming axis. Since $K$ is internal, the second cycle lacks the edge representing the terminal face of $B$. A third visit must therefore carry the same label and trace the symmetric difference of the two cycles, including this edge.

At each corner of $K$ the terminal visit of $B$ occupies three vertices of $R$, leaving at most one for the visit on $K$. If $D$ joined $C$, then $K$ would be opposite $R$ in $C$. Each exposed lateral of $C$ would contribute two root vertices, and only $G$ could cover a lateral since $E$ avoids $R$. Thus $D$ joins $G$. If both active arms are short, the same argument forces $E$ to join $G$, so $G$ must join $C$. Otherwise $G$ extends $A$ and $E$ joins $C$ or $G$. Write $J=P\cap G$, where $P\in\{C,A\}$ has only the joins $J,R$.

The bound of one root vertex forces $K,J,R$ to be successive parallel squares. If $K$ met $J$, the visit at an endpoint of $K\cap J$ would include both other faces of $P$ there. Both are exposed since $K$ avoids $R$, and at least one contains an edge of $R$. Thus $K$ is opposite $J$. If $J$ met $R$, the lateral of $G$ through $J\cap R$ would be exposed since $E$ avoids $R$. It would reach $K$ and contribute both endpoints of $J\cap R$.

Suppose $E$ joins $G$, necessarily along a lateral. At a corner of $K$ on this lateral the visit contains the corner and its neighbors in $D,G,E$, so it meets every face of these cubes. The terminal visit meets every face of $B$. Neither remaining first cube can supply a lateral face for the third visit, since it would require two root vertices. The face opposite $R$ in $P$ is glued, and a short terminal requires three root vertices. This excludes the join to $G$.

Thus $E$ joins $C$ opposite $R$, and $A,G,D$ form a straight chain. At each corner of $K$ the quadrangle and the terminal triangle of $B$ share two edges, leaving a triangle for the third visit. Only the far terminal of $E$ can supply it, since corners on $C\cap E$ have quadrangular links. Both angular steps stay on this terminal, so the remaining direction is axial in both $G$ and $E$. Following it brings $A\cap G$ and $C\cap E$ to one exterior vertex, requiring $3+3>4$ vertices of $R$.

\paragraph{A tree of five cubes and a singleton.}
We first show that if three tree visits occur at one exterior vertex, all three must be triangular. For a link with $q$ directions and $\ell$ edges, minimum degree two and Eq.~\eqref{eq:forestcount} give
\begin{equation}\label{eq:fivebudget}
 3\le q\le\ell,\qquad 1+q+\ell\le(4\cdot5+4)-2\cdot7=10 .
\end{equation}
For $q=3$ the link is triangular. Otherwise $q=4$, $\ell\in\{4,5\}$, and only one visit can be this large since $9+9+7>24$.

Suppose one visit is larger than a triangle. A quadrangle comes from two cubes at a join, two short root paths, or a cap with a path lengthened once. Five edges require the cap and two length-two paths. Each larger visit uses at least four vertices in each of two cubes. The two triangular corners use seven each, so at least four distinct cubes occur, including two first cubes. A first cube contributes at least three root vertices to a triangle and at least two to a larger visit. Thus both first cubes belong to the larger visit, based on $R$ with two length-two paths.

The two triangles outside the star cannot adjoin each other or either occupied first cube. Each uses at least three vertices per joining face, and the larger visit uses at least two per face of its first cubes. Both triangles must therefore adjoin the unused first cube. Together with the root visit they require $3+3+3>8$ vertices there.

A root visit of rank at least two cannot coexist with two more tree visits, since its link is not triangular. Thus it needs the singleton and one regular tree partner at each corner. Their independent labels force their two cycles to cover exactly the root paths. Each cycle uses two paths, so $3\le j\le4$. The singleton uses the cap and a length-two path through an arm $B$.

If $j=4$, the cycles use disjoint pairs of paths. The regular cycle has length $h-3$. Adding its base vertices to those of the root visit in Eq.~\eqref{eq:rootfootprint} gives
\begin{equation}\label{eq:fourpaths}
 (2h-1)+\bigl(1+2(h-3)\bigr)\le24,\qquad h\ge7 .
\end{equation}
Thus $h=7$. The three arms have length-two paths, so the root visit uses seven vertices in each first cube. The regular quadrangle uses six vertices in each of two cubes at a join, necessarily the two remaining cubes. To connect the tree, one of them must join a first cube. The two visits would use at least $2+3>4$ vertices of that joining square.

It follows that $j=3$. The singleton follows the cap around all four corners, matching all four laterals of $B$. If $B$ is short, this matches its entire shell. The regular partner alone matches the other arm, so both carry bit $u$. With singleton bit zero, the bit $v$ on $B$ is $u$ if the partner follows $B$ and zero if it follows the cap. In the order (other arm, $B$, singleton, cap), Eq.~\eqref{eq:caprule} gives
\begin{equation}\label{eq:shortflip}
 (u,v,0,u+v),\qquad (u,v+1,1,u+v+1).
\end{equation}
Changing the singleton bit toggles $B$ and the cap. Together they project to the singleton shell, so both assignments give the same opposite sums and satisfy the side equations. The singleton occurs only here and $B$ uses at least three root vertices at every corner. Thus for fixed $u$ we can add the two local weight tables with their affine offsets, cap weights and base parities. The representative with singleton bit zero has rank one.

If $B$ is longer, its intact laterals force a straight extension to $G$. Let $A$ be the other active first cube, $C$ the third and $E$ the remaining cube. The regular partner again traces an angular square whose assigned cubes avoid $R$. It cannot use $G$, since $B$ occupies three vertices of $B\cap G$ at each position. A lateral cap uses two vertices there, and an internal lateral square uses both endpoints of its common edge there at some position. For the opposite square, every exposed lateral would use two vertices there, so all four would need attachments.

The partner is therefore capped on $E$. Since $E$ avoids $R$, it can join a first cube only opposite $R$. In $B$ this face already joins $G$. The four laterals of $A$ are intact, so the partner matches the cap and the two-edge path of $A$ at every corner. Thus $E$ can attach only opposite its cap. If it joined $A$, each visit would occupy three of the four vertices of their common square.

Suppose $E$ joins $G$. Choose a corner of $B\cap G$ on the new join if it is lateral, and any corner otherwise. The visit there uses three root vertices, excluding visits on $R$ or in $A,C$. In each incident cube its base squares contain the corner, its three neighbors and the diagonal vertex of an exposed face. At most three vertices remain, too few for another corner and its three neighbors. If $E$ joins $G$ opposite $B\cap G$, a visit in $E$ would still require three vertices of $G\cap E$, of which at most one is free. The singleton triangle alone cannot match a cycle of length at least four.

Hence $E$ joins $C$ opposite $R$. Following the matched laterals of $A$ and $E$ brings the terminal of $A$ and $C\cap E$ to one exterior vertex. Each visit uses three vertices of $R$, contradicting disjointness.

In both tree sizes each remaining root visit thus carries a single label along all its occupied paths. Four simultaneous visits must all be triangular by the $28$-vertex bound for six cubes and the preceding count for five with a singleton. This excludes switches, so Lemma~\ref{lem:visits} completes both cases.

\subsection{Two multiple squares}

Separate components give two three-arm stars, covered by Lemma~\ref{lem:twostars}. In one tree two multiple squares $R,T$ require at least five cubes. Only one cube at each root lies on their connecting path, possibly the same cube, so the number of cubes on it is at most
\begin{equation}\label{eq:rootdistance}
 6-(r_R-1)-(r_T-1)\le2.
\end{equation}
A third multiple square would require at least $1+3\cdot2=7$ cubes by Eq.~\eqref{eq:forestcount}.

\paragraph{Two connecting cubes.}
Let $K$ be their join. The other four cubes are short arms. At a corner of $K$ off $R,T$, the quadrangle uses three vertices of each level, hence at least two of each root. A short arm would need three free vertices on its root. A second connecting visit would need two free vertices on $K$, since every lateral uses two and a terminal cannot occur alone.

Such a corner fails to exist only if $R,T$ meet $K$ on opposite edges. At $K\cap R$ the three private faces give a path between the root directions, using three vertices each of $K,R$ and two of $T$, one across $K$ and one on the far level. The same counts exclude both kinds of partner. Thus the opposite equations and interior continuation force all private faces to vanish. In each cube the laterals connect through the far face or form a band if it was removed. At least two lateral pairs continue across $K$.

\paragraph{One connecting cube.}
Let $A$ connect the roots. Suppose all outer arms are short, allowing a singleton or an extra cube on a private face of $A$. For opposite roots the four laterals form a strip. At each corner used by the strip the incident laterals have equal label and use three vertices per root, excluding other visits of the stars. A singleton triangle must complete the two edges with the cap, since other arms give length-two paths with different axes. The match continues across the strip and around the actual cap, closing after four steps. Without a singleton the strip vanishes. With a lateral attachment, a corner on the opposite lateral still uses three vertices per root and two on the attaching square. The added terminal needs three on that square. Thus the strip and the connected replacement faces vanish.

For adjacent roots put $e=R\cap T$. At an endpoint of the edge opposite $e$, the private triangle uses seven vertices of $A$, three on each root. Only a singleton can match. At the other endpoint square uniqueness forces the fourth private face. At a neighboring corner on $R$ off $T$, the two matched private faces use three vertices of $R$ and two of $T$. The singleton's third face forces the cap, since another visit cannot fit and any further arm leaves two distinct edges. The same argument applies to $T$.

For an attachment on a private face of $A$, choose an endpoint of the edge opposite $e$ on that face. The quadrangle uses three vertices per level and at least two per root. This excludes a second visit to the added cube and all short arms. Continuation eliminates the private disk.

Each singleton match allows us to toggle its shell, the private faces and both caps together. Fewer than three vertices remain free on either root, even at the endpoints of $e$ for adjacent roots, where the caps cover both roots. No short arm can therefore interfere with this choice. Sum with offsets and base contributions as in Lemma~\ref{lem:pages}.

\paragraph{An extended outer arm.}
Finally let one arm at $R$ extend by one cube, with levels $L,M,N$ as in Lemma~\ref{lem:onearm}. A regular visit of this arm using at most one vertex of $R$ must be a far terminal triangle. All four far corners qualify if straight, only the two at $N,z=1$ if bent, since nearer corners and middle visits use at least two root vertices.

For opposite roots only such a terminal can match the strip and cap at $T$. Continuing around the cap requires four terminal positions, excluding a bend. In a straight arm the step along the strip reaches $M$, where the strip and the middle visit each need three vertices of $R$.

For adjacent roots the private triangle opposite $e$ likewise requires a far terminal. Its neighbors, the other endpoint and one corner on each root off $e$, use respectively three, three and two vertices of $R$. A straight step to $M$ conflicts with all three. In a bend the steps to $M$ and to the nearer terminal each need at least two root vertices, but only one destination allows this. Thus the private connecting faces vanish.

At a middle corner off $R$ no other visit of that star fits. Only two arms at $T$ with equal labels and zero cap can match the quadrangle. Two consecutive corners align the slabs as in Lemma~\ref{lem:onearm}, giving a genuine square over the missing face $R$. At each corner of this square the two matching arms or one terminal preclude another $T$ visit. The count of occupied vertices on $M$ in Lemma~\ref{lem:onearm} excludes another extended disk. The remaining short arm at $R$ lacks lateral partners, since its axis differs from both angular directions. Hence the $R$ cap must occur with the disk label. If available, it gives an independent flip with the disk and matching pair, since middle corners determine the pairing and both projections close. We sum over this flip as above.

\paragraph{The remaining cap equations.}
Once the connecting faces vanish, Eq.~\eqref{eq:caprule} holds separately at each root. When the roots share an edge $e$, a short terminal determines its projected ring. At either endpoint of $e$ the other angular edge forces the cap parity. The three nonshared edges determine the ring and its arms, and the radial edges determine the last side. Thus each star satisfies its own equation on $e$, and addition recovers the physical row. With the original cap availability, Lemma~\ref{lem:twostars} applies even to one remaining arm on a side. This exhausts the forests with a multiple square.
\section{Cycles of joins with a multiple square}\label{app:cyclic}

\begin{proposition}\label{prop:cyclic}
Suppose $|F|=6$ and some square belongs to at least three measured cubes. As in Section~\secref{sec:six}, let $r_f$ count the measured cubes containing $f$ and suppose $t=\sum_f\lfloor r_f/2\rfloor\le4$. If the incidence graph of the measured cubes and their shared squares contains a cycle, the sum in Lemma~\ref{lem:pages} can be evaluated in polynomial time.
\end{proposition}

We first separate the contacts and treat a three-member ring with all arms at one join, where two singletons can meet an interior corner. In the remaining configurations we reduce the side equations to identifications and use vertex counts to exclude switches in the opposite equations.

\subsection{The cyclic part and its contacts}

A shortest incidence cycle uses $h$ shared squares, where $3\le h\le t\le4$ since two cubes share at most one square. Its cubes form the ring. A member bends if its joins are adjacent. A bend for $h=3$ forces a common edge. For $h=4$ opposite bends do likewise, since the other two members meet along both hinges and cannot share a square. Without a common edge there are no bends for $h=3$ and at most two consecutive bends for $h=4$.

In the separated union $Y$, each level around a common edge has a center, $h$ neighbors and $h$ opposite corners. Otherwise each join identifies four vertices, and at a bend the extra pair intersection cancels the triple intersection. Before attaching arms the ring has vertex count
\begin{equation}\label{eq:ringcount}
 \begin{cases}
  2(1+h+h)=4h+2 & \text{around a common edge},\\
  8h-4h=4h & \text{otherwise}.
 \end{cases}
\end{equation}

For $h=4$ there is one arm and a singleton or two arms at distinct joins. For $h=3$ write $R_1,R_2,R_3$ for the joins. Their extra arms are distinct. A fourth join $D$ forces all multiplicities into $\{2,3\}$. It may be separate or attach cubes to a ring member or arm.

If $D$ joins existing cubes, they must be arms at distinct joins. The member between $R_1,R_2$ could only join an arm at $R_3$, but the triangle through $R_1,R_3,D$ would require two faces opposite $R_1$ in this member or three faces through one edge. Joined arms form a triangle with their common ring neighbor. Both triangles are straight or surround the same edge. Taking joins as vertices and cubes as edges gives $K_4$ or $K_4$ minus an edge, the latter possibly with a leaf or separate singleton.

Around a common edge the cyclic part is contractible, as are its extensions by trees along squares. This excludes marks by Lemma~\ref{lem:starcontacts}. We call a straight three-member ring a belt and its transverse squares levels. By Appendix~\secref{app:contacts}, a cube without a belt join meets the belt in at most an edge or vertex. A lateral attachment meets it precisely at its join, as does an arm attached at a level since each pair of disjoint levels lies in a common cube.

A separate singleton or three-arm star receives at most three marks, too few for a cycle in either bipartite graph. A separate pair receives at most four from the belt and arm, at most two per cube. Any four-cycle lies on one cube, since an excursion outside the joining square and back takes at least three edges. Thus the pair is unmarked. For trees attached to the belt, remove leaves successively. Off its join an end attached to an arm receives at most one edge from the belt and one from another cube. A direct attachment then has at most two nonbelt cubes supplying edges off its join. Neither a cycle nor a returning excursion fits.

If $D$ joins arms at different levels, it is opposite each old level since the other arm avoids that level. The four levels are disjoint with no further slab contacts. A remaining leaf cannot support an excursion. This proves separation for $h=3$.

For $h=4$ without a common edge, Appendix~\secref{app:contacts} excludes extra internal contacts. Consider an arm at a join. Either remaining ring member can meet the join only across an intervening bend, so its intersection with the arm is then just the hinge. Of at most three marked edges off the join, only one from the last cube can meet it. This excludes cycles and excursions.

Any remaining marks form a four-cycle on a singleton, one edge per ring member. By Appendix~\secref{app:contacts} the carriers are straight and cyclically ordered. The singleton square bounded by this cycle runs around the belt and meets the transverse join in one vertex. We keep it as a cap. The component has at most $16+4+4=24$ vertices. At an ordinary corner of either square the boundary directions are joined by the cap and three two-edge paths, two in the belt and one in the attachment. We treat this case below for $t=4$.

Except at this cap, side equations separate on lifts to $Y$. Visits at distinct physical centers share no base vertex, and different lifts of one center use disjoint link edges. Around a common edge every two cubes meet on it or a square, so $Y\to X_F$ makes no further identifications within the component. Across components we count visits separately even for different lifts of one center.

With opposite joins, a visit uses at least three vertices of its own level and of each level it enters. Two visits sharing a level in $Y$ would therefore overlap on at least two vertices. A common diagonal vertex forces the same square by the common-face axiom. A visit from another level has only one immediate neighbor there, while visits based there at the same physical center have the same lift and count together.

\subsection{A three-member ring with one multiple join}

Suppose all arms on the straight belt attach at $R_1$, leaving singletons or a separate pair. Each arm off $R_1$ is a five-face disk with one bit per lift. In Eq.~\eqref{eq:caprule} the cap bit is the sum of the arm bits and the two incident belt bits, counted separately. An unavailable cap requires zero sum. Every visit in this component uses at least three vertices of $R_1$, allowing only one per exterior vertex, with all paths at a root corner counted together.

An interior quadrangle at $R_2$ or $R_3$ cannot be matched by one singleton. A separate pair could match it only at its middle quadrangle. Two steps from there reach terminal triangles, but at most one corresponding belt step reaches $R_1$. At least one step would therefore leave an interior quadrangle against a single triangle. Thus a nonzero belt label requires one arm and two singletons. The two singleton triangles split each interior quadrangle along a diagonal. Both carry its label, since parity requires both triangles whenever the quadrangle is selected and they cannot cancel alone.

The triangles group lateral faces by slab or by angular edge. This persists along angular steps since each singleton carries its two faces across the edge. A split by slab at one interior level puts all four middle laterals in one singleton. Its cap closes the angular circuit, forcing the same split at the other level.

Suppose instead that the triangles group by angular edge at both interior levels. Then one singleton carries three successive laterals from $R_1$ through $R_2,R_3$ back to $R_1$. The middle lateral is traversed between opposite edges, so the fourth connects distinct end images of $R_1$. At the starting corner the singletons on adjacent angular edges exhaust both visits. Their distinct fourth laterals share the direction to the other end image determined by the three longitudinal steps. This direction differs from both angular directions since each lateral has four distinct vertices. Neither lateral is a cap, so an opposite mate must step toward the other root image through a slab or arm. This would add an interior or terminal visit to the root visit there, a contradiction.

It remains to sum the slab configurations. Cutting at $R_1$ gives a lifted strip of three slabs that closes angularly with one bit by binary continuation. Four laterals fix each singleton partner. None can serve another strip, since every lateral exhausts its interior corner visits and each cap has interior visits or root visits at all corners. Interior singleton caps cancel, leaving one cap with the strip bit at each end.

An arm terminal matches one or two identical singleton triangles summing to the arm bit, since two distinct triangles cannot sum to a triangle. The terminal square and two laterals force the remaining laterals by completion at adjacent corners. Each singleton leaves only its root cap. Any remaining singleton at a root ring has at most one cap there. Its other two faces force an identical singleton triangle, hence the same shell by completion. Their sum vanishes, as it does away from root rings.

Root rings are vertex-disjoint by the count of occupied vertices on each level and unique angular continuation. Sum private arm and cap choices at each ring. Each longitudinal direction fixes its pages, allowing at most two strip ends. Sum the resulting paths and cycles, including loops, by Eq.~\eqref{eq:pathsum} with parities on $H$. Without the belt only arm disks need matching. With a separate pair every occupied face pairs across components. Adjacent faces have the same partner projection since two projections of either component cannot share a vertex. This gives bounded blocks.

Around a common edge the ring cubes are products of an interval with squares $c,p_i,q_{ij},p_j$ in cyclic order, $1\le i<j\le3$. The central edge lies over $c$. As before, suppose all arms attach at one join, leaving singletons or a pair. Only the arms and their possible cap contribute along the central edge. The disk bits propagate this cap equation around the join, so the original three-cube boundary satisfies the side equations separately. This sphere has one bit per lifted copy. One arm with its cap gives a singleton shell, two arms a pair. The summations for $3+1+1+1$ and $3+2+1$ in Appendix~\secref{app:separate} apply since the pieces have disjoint exposed squares and separate side equations. Three arms give a star.

A three-arm star with separate side equations arises at a central join of multiplicity five or beside either ring. Each star visit sees at least three root vertices, each straight belt visit three per level. In a central ring only the two center visits can coexist and every face has a noncentral corner. Thus opposite rows pair across pieces even for coincident base centers, since pages on one radial edge cannot repeat an opposite square. Each matching ring corner has one bit. Summing paired labels along its corresponding direction gives each star side parity, so the identifications suffice.

\subsection{Side equations around a common edge or between opposite joins}

A side row splits if its labels pair equally, preserving the homogeneous kernel. Otherwise it is a branch, as in Appendix~\secref{app:contacts}. At each exterior vertex let $s$ count the remaining pages and $o$ the odd-degree directions in the group links. Equations~\eqref{eq:smallcount} and~\eqref{eq:seedboundary} give
\begin{equation}\label{eq:cycliccount}
 2s+\frac{o}{2}+e_{\ge4}\le |S|=36-2t .
\end{equation}
For $t=4$ a trivalent direction gives $o\ge2$, so $s\le13$. Opposite mates limit the projected link to $\lfloor13/2\rfloor=6$ edges. A $K_{2,3}$ group fills all six edges and requires an identical partner, since two smaller cycles would give $s\ge6+4+4=14$. Each group uses $1+5+6=12$ vertices including its center, neighbors and opposite corners.

Suppose all cubes of the ring component share an edge. Take the squares containing it as vertices, each cube over $c,p_i,q_{ij},p_j$ as an edge $ij$. Free squares have degree one. This gives a triangle or four-cycle with leaves, or one of the two additional cyclic graphs with any attached leaf. The vertical square on $cp_i$ is a cap exactly when $i$ has odd degree. At $p_i$ the link joins the central and vertical directions by one two-edge path per incident cube and the possible cap. At $q_{ij}$ it is a triangle.

The remaining components of this type have at least five cubes, since we have treated three-member rings with all arms at one join. Each visit in the component uses a central vertex. A branch at $p_i$ using the cap occupies both. The cap and two or more paths require at least five edges, while the only possible partner is a singleton triangle. Without the cap, four paths require $s\ge2\cdot8>15$, so a branch uses exactly three.

If one path uses a leaf edge $ij$, follow the step from $p_i$ to $c$. The three paths give three squares through $cp_i$. Since $j$ is a leaf, $(c,p_i,q_{ij},p_j)$ can pair along $cp_j$ only with the cap at $j$. This cap uses both central vertices, leaving at most three singleton faces to match four squares. Thus $i$ has three core neighbors, impossible for $t=3$ since the core is a triangle.

For $t=4$ the three paths form a $K_{2,3}$ link requiring an identical partner. At $c$ a cap uses both central vertices and without caps the link has at most four core vertices. Thus both visits are peripheral. In $K_4$ and $K_4$ minus an edge, distinct vertices with three core neighbors are adjacent. Each visit uses its own $p_i$ at both levels and all three neighbors at its level, forcing overlap. This excludes peripheral branches. At $c$ the nonvertical equations split by transport to the other endpoint. Summing link degrees for each label gives the vertical equation.

Now consider a three-member ring with opposite joins throughout. Take all levels, including terminals, as vertices and slabs as edges. Visits occupy disjoint sets of levels, comprising their own and all those entered. A branch uses at least three paths between the angular directions, counting the cap, hence at least three levels. Two partners need four more levels and a single partner must itself branch. With at most six levels only two diamonds fit, each using three levels via a cap and two paths of length two.

With one leaf at each of two or three belt levels both diamonds need the third level. With two leaves at one and one at another, the degree-four level has no cap. The additional cyclic graphs have at most five connected levels. For a new triple at an arm terminal, the old diamond must use both belt neighbors and the new one both leaves. Matching gives a belt quadrangle against a terminal triangle, occupying five levels and leaving no partner.

Two cases have seven levels including a singleton. With one leaf each at $R_1,R_2$, a branch at $R_1$ needs two triangles since matching diamonds would share $R_3$. Only the singleton and the leaf at $R_2$ can supply them. The branch must use its own leaf and the slab to $R_3$, where the full quadrangle occupies all belt levels, leaving only the singleton.

For an extended arm $R_1,M,N$, the branch uses both belt slabs, leaving the singleton and terminal triangle at $N$. The triangle stays terminal along angular steps since the next corner also needs two triangles. Its axial step to $M$ must match a step into another belt level. Both quadrangles would then use $R_1$. Without a cap a branch needs four levels and no second branch is available.

\subsection{The remaining side equations at support 28}

For $t=4$ there remain four-member rings without a common edge and three-member rings with a fourth join. The roots are the multiple joins and, when present, the singleton square attached along the belt. Only their boundaries can support three pages in one side row. Elsewhere the cubes form a chain or closed fan with at most two exposed ends.

In a three-member fan with one old arm and no new triple through the central edge, only the old cap and adjacent arm face or its binary replacement meet that edge in the boundary. Deleting the central edge leaves a root path sharing at most a vertex or edge with the new root. Trimming free ends leaves at most the new root circle. A high (degree-three) direction persists across its side square, where the link has another odd direction. Hence nonbacktracking walks of high directions stay on the trimmed boundaries.

By separate side parity each used lift in $Y$ needs two pages. Directions of degree two or three thus lift uniquely, placing each connected link of such directions at one lifted center. The same holds for a nonsplit direction with four distinct labels, since paired lifts would force equality. We may follow shared projected directions separately in each group.

\paragraph{Excluding two copies of $K_{2,3}$.}
Each group needs its center and two neighbors on root boundaries. A single root cannot supply the required $2\cdot3>4$ vertices. With two roots Eq.~\eqref{eq:ringcount} gives at most $24$ connected vertices except in a three-member fan with two old arms and a binary attachment. Attaching an arm or a cap along a square adds at most four vertices.

In every case with at most $24$ vertices, even with a singleton attached along the belt, some root arm has a free terminal. Both centers lie on root boundaries. Reaching the terminal requires both laterals at a root corner by the binary side, using three terminal vertices and excluding the other group there. This leaves at most $24-1<2\cdot12$ vertices.

In the exceptional fan the roots share the central edge, so each group must use exactly three of their six vertices. Off the edge all three incident cubes supply two-edge paths, since $K_{2,3}$ lacks a direct cap. In the common cube the face toward the central edge sees a fourth root vertex on the other root. Its binary replacement would lengthen the path. Thus the centers are the central endpoints, with high directions pointing off the edge by disjointness. At least one level keeps the common face between those directions. Each direction there needs all three faces besides its cap, since a cap uses four root vertices. The common face then joins the high directions directly, impossible in $K_{2,3}$.

\paragraph{The remaining link types.}
By Appendix~\secref{app:small}, a trivalent direction now lies in a diamond, a theta graph of lengths $1,2,3$, or $K_4$. After each step in such a direction the incoming direction is adjacent to another trivalent direction, giving a distinct outer edge of degree at least four. By Eq.~\eqref{eq:cycliccount},
\begin{equation}\label{eq:highcount}
 e_{\ge4}\ge o,\qquad 2s+\frac{3o}{2}\le28 .
\end{equation}
A six-edge group with a trivalent direction has $s\ge12$ and even $o\ge2$, forcing $(s,o)=(12,2)$ by Eq.~\eqref{eq:highcount}. An identical partner violates $o=2$, while cycles cannot match its odd degrees.

For a diamond Eq.~\eqref{eq:highcount} leaves at most $\lfloor(28-3)/2\rfloor-5=7$ further pages. Six projected edges force $s=12$ and multiplicity two, again requiring cycles to reproduce odd degrees. On five projected edges only another diamond can have a trivalent direction. Otherwise two cycles cover the diamond, since three need nine pages. The possibilities are the two triangles or a triangle and the outer quadrangle.

For a nonsplit direction of degree $j\ge4$, each neighbor needs another edge. Each edge covers at most two neighbors and every group edge needs a mate, giving
\begin{equation}\label{eq:highdegree}
 2\bigl(j+\lceil j/2\rceil\bigr)\le s\le14,
\end{equation}
so $j=4$. The labels are distinct, since a repeated pair forces a second pair.

Delete this direction. Summing side rows on each remaining component gives zero sum on its edges to the deleted direction. A component with one neighbor forces a zero label, and one with two neighbors forces equal labels. Thus all four neighbors are connected, requiring at least three edges. Since $2(4+3)\le s\le14$, exactly three remain, forming a tree on the neighbors. Now $s=14$ implies $o=0$ by Eq.~\eqref{eq:cycliccount}, ruling out a path. The tree is a star, giving four paths of lengths $1,2,2,2$ between degree-four directions. Its seven mates form an identical group since cycles would pair labels.

The groups require $2(1+5+7)=26$ vertices. One root cannot supply both and two allow at most $24$ except in the exceptional fan. In that fan follow a degree-four direction to a corner off the shared edge. The direct path is the root cap, using both central vertices. The other group needs one, excluding a four-term branch.

\paragraph{Following the two trivalent directions.}
Along either trivalent direction each diamond contributes three faces at the next corner. A diamond and two cycles transmit $3,2,2$ faces through the same exterior edge. The common path of the cycles carries the sum of their labels, the other paths their individual labels. These three distinct labels keep the partners distinct under transport.

If the high directions stay on one root, uniqueness through two incident edges makes the direct path its cap. Both two-edge paths keep their labels around the four corners. In a mixed configuration the cap determines the triangle and quadrangle roles. After four steps the cap and each partner return, tracing closed nonbacktracking walks of length four, hence simple four-cycles.

Each two-edge path transports an axial neighbor around the circle along its lateral squares. The four axial vertices are distinct since consecutive ones are adjacent and the neighbors of each differ by square uniqueness. Each axial or angular vertex belongs to the base squares at three or more of the four successive positions. Thus any two counted vertices occur together and cannot coincide. Besides the four angular vertices, a triangle uses one axial ring of four vertices and a diamond or quadrangle uses two. Thus
\begin{equation}\label{eq:fourcorners}
 \begin{aligned}
  \text{diamond and two triangles}&\quad 12+8+8=28,\\
  \text{diamond, triangle and quadrangle}&\quad 12+8+12=32,\\
  \text{two diamonds on fixed roots}&\quad 12+12=24 .
 \end{aligned}
\end{equation}

For intersecting roots the local count $10+7+9=26$ excludes a triangle and quadrangle except in the exceptional fan. There a step in a trivalent direction off the central edge gives a diamond whose cap uses both central vertices. Every visit avoiding them needs the binary attachment, since all earlier visits see a central vertex. Such a visit uses both laterals or the terminal, hence three vertices of the joining square. Two such visits would need six vertices on this square.

If both partners are triangles, they share the unique triple face. All three groups follow it in both trivalent directions, so Eq.~\eqref{eq:fourcorners} still gives $28$ vertices. Two diamonds on circles sharing an edge need $4+3>6$ root vertices at a nonshared corner. For circles meeting in one point, some step has neither center there, since the groups use disjoint sets of base vertices, each including both high neighbors. This requires $4+4>7$ vertices.

\paragraph{A mixed diamond on a single root.}
Only two triangular partners with five connected cubes and a singleton remain. At least one triangle belongs to the component and its four angular corners avoid the active root by the preceding count. Off the root of a noncentral four-member ring, joins form a chain, each replacing one link edge by two. A triangle therefore occupies an unmodified cube corner. Successive triangles share two faces, forcing one cube to supply the angular face and four laterals. Only the opposite face can be joined, excluding ring members. An arm terminal sees three root vertices, also impossible.

For a three-member fan with a new triple on an old boundary face, both new leaves fail the terminal test. The only old triangle spanning several cubes is central, and an angular step to $p_i$ would meet a quadrangle off the new root. A straight belt has no old triangles away from an added lateral triple.

For a straight belt with an arm at $R_1$ and binary attachment at $D$, only the new leaf terminal can supply the triangular partner. Its eight vertices force $D$ to avoid $R_1$. An arm extension would then be straight, already treated. Otherwise $D$ lies between $R_2,R_3$.

One diamond path follows the belt, say toward $R_2$. At a corner of $R_2\cap D$ replacing one quadrangle edge by two gives five faces. These see three vertices of $R_1$ and a corner and its neighbors in the attachment, excluding both terminals. Another regular belt visit needs at least two vertices per level and three on its own, while a root visit needs three on $R_1$. Any two belt vertices lie in one slab, hence are physically distinct. The terminal centers are also distinct from this corner since the old terminal avoids the belt and the new one is opposite $D$. The singleton cannot match five faces alone.

\paragraph{Two disjoint roots.}
With two old belt roots both diamonds must enter the third level to avoid the partner root, forcing overlap. A new lateral triple disjoint from the old root meets both other levels, blocking the old diamond's belt path. A disjoint triple on the old arm gives the straight case. In a three-member fan only the new circle survives trimming.

Each root in a four-member ring needs a two-edge path through a ring cube. A bend would interrupt it at the hinge, so the cube is straight and its opposite level fully used. Only two other levels remain, forcing each diamond to use one and its own leaf. The four levels are pairwise disjoint, so the ring is straight. Matching a leaf to the belt puts a terminal triangle against an interior quadrangle on five of six levels, leaving no partner. Thus the leaves match, as do their terminals by completion and both root caps.

The diamonds exhaust each high corner. At a terminal the visits occupy four levels, leaving at most one more visit, which cannot contribute a nonzero label to a canceled terminal row. Flipping both leaf strips, their terminals and the root caps therefore preserves all side and opposite equations. The common leaf bit $v$ is private to the two rings. If $u$ is the common belt bit, Eq.~\eqref{eq:caprule} gives $u+v$ on both caps. For fixed $u$ the choices in the order (leaf, first cap, second cap) are
\begin{equation}\label{eq:leafsum}
 (0,u,u),\qquad (1,u+1,u+1).
\end{equation}
Sum both weights with their affine offsets and parities on $H$. Use $v=0$ as representative, so both caps carry $u$ and close the belt paths. The local sum includes both cap weights and parities. Distinct pairs have disjoint leaf and cap pages since any angular corner determines the pairing. Only binary identifications remain there.

\subsection{The opposite equations}

To apply Lemma~\ref{lem:visits} we need at most four visits and no switches. In each group the link edges of a fixed label form a graph of even degrees. Split it into simple cycles, one per visit. Five visits force equality throughout the bound from Eq.~\eqref{eq:cycliccount},
\begin{equation}\label{eq:fivevisits}
 15=5\cdot3\le s\le18-t\le15.
\end{equation}
Thus $t=3$ and all five cycles would be triangles. In a straight component only one triangle can use a given root corner, since each needs the same direct path. The visits use disjoint sets of at least two levels each, so five require at least ten levels. With at least one arm on the three-level belt, even counting two levels per singleton gives at most eight.

In a central component every visit sees a central vertex. At the center only the original ring triangle avoids caps. Any other triangle there uses both central vertices and two cap edges. With $a$ arms at distinct joins there are at most $2a$ cap edges, hence at most $1+a$ triangles there. A center group with two triangles excludes further component visits, allowing at most $(1+a)+(3-a)=4$ visits including outside cubes. Otherwise the two central vertices bound component visits by two, again excluding five.

In a switch the four simple cycles have distinct centers by Lemma~\ref{lem:visits}. Each group therefore contributes one cycle. A cycle of length $\ell$ lifts to a cycle using $1+2\ell$ base vertices. By Eq.~\eqref{eq:ringcount} the ring has at most $4h+2$ vertices and each attachment adds at most four. Comparing the counts gives
\begin{equation}\label{eq:noswitch}
 \begin{aligned}
  \text{partition }6 &\qquad 4\cdot7>26,\\
  \text{partition }5+1 &\qquad 7+7+9>22,\\
  \text{partition }4+2 &\qquad \lfloor18/7\rfloor+\lfloor12/7\rfloor=3.
 \end{aligned}
\end{equation}
This rules out a switch in $6$ and $4+2$. In $5+1$ the three visits in the larger component must be triangular. Together with the singleton they give four triangles, again excluding a switch. Lemmas~\ref{lem:visits} and~\ref{lem:pages} give polynomial-time evaluation, proving Proposition~\ref{prop:cyclic}.

\clearpage
\begingroup
\small
\phantomsection
\addcontentsline{toc}{section}{References}
\urlstyle{same}
\bibliographystyle{unsrturl}
\bibliography{references}
\endgroup
\end{document}